%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{angbracketleftbig}{27E8}
  \pdfglyphtounicode{angbracketrightbig}{27E9}
\fi
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{tikz-cd}
\definecolor{DarkRed}{rgb}{0.5,0.1,0.1}
\definecolor{DarkBlue}{rgb}{0.08,0.19,0.45}
\definecolor{ForestGreen}{rgb}{0.03,0.36,0.20}
\usepackage[colorlinks=true,linkcolor=DarkRed,citecolor=ForestGreen,
  urlcolor=DarkBlue,linktocpage=true,pagebackref=true,bookmarksnumbered=true,
  pdftitle={Abel-Jacobi Orbits and Griffiths Groups on Fixed Threefolds with Trivial Canonical Bundle},
  pdfsubject={Algebraic cycles on fixed threefolds},
  pdfkeywords={Griffiths groups, Hodge theory, Abel-Jacobi maps},
  pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\crefname{appendix}{Appendix}{Appendices}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1}\enspace\ignorespaces}
\allowdisplaybreaks[2]
\setlist[enumerate]{leftmargin=2.25em,label=\textup{(\roman*)},itemsep=2pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\kk}{\overline{\mathbb Q}}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\VV}{\mathcal V}

\newcommand{\redAJ}{\overline{\mathrm{AJ}}}
\newcommand{\lev}{\mathrm{lev}}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\van}{\mathrm{van}}
\newcommand{\gr}{\mathrm{gr}}

\newcommand{\im}{\operatorname{im}}
\DeclareMathOperator{\AJ}{AJ}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Griff}{Griff}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\id}{id}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\newcommand{\oaisrc}[1]{\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/#1-December-11-2026/build/main.tex}{source at \texttt{25d68c07}}}
\title{Abel--Jacobi Orbits and Griffiths Groups\\ on Fixed Threefolds with Trivial Canonical Bundle}
\author{Kun He\\[1pt]\small Renmin University of China\\[-1pt]\small\href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}
 \and Wenjie Jian\\[1pt]\small Beijing Institute of Technology\\[-1pt]\small\href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study one-cycles on a fixed smooth connected complex projective threefold with trivial canonical bundle.
For every such threefold, including rigid and irregular ones, we prove that the reduced Abel--Jacobi image and the rational Griffiths group have countably infinite dimension.
For each subfield $F\subseteq\C$ of finite transcendence degree over $\Q$, we construct a sequence of integrally null-homologous cycles whose real Betti coordinates in the full intermediate Jacobian are jointly algebraically independent over $F$.
Consequently, simultaneous integer multiples of any finite tuple of distinct terms are dense in the corresponding product of Jacobians.
For a model over the algebraic numbers the cycles can be taken over that field.
The proof uses Schnell's tube theorem to determine the translations in the cohomology of moving complements, then applies mixed Hodge optimality and period comparison to a family and its conjugate.
We also give an exact search algorithm over the algebraic numbers and compute invariant Griffiths groups for two families of Fano hypersurfaces with specified block actions.
\end{abstract}
\input{sections/01-introduction}
\input{sections/02-comparison}
\input{sections/03-surfaces}
\input{sections/04-specialization}
\input{sections/05-coordinates}
\input{sections/06-cycles}
\input{sections/07-joins}
\clearpage
\input{sections/08-questions}
\bibliographystyle{alpha}
\bibliography{refs}
\clearpage
\appendix
\input{sections/09-search}
\end{document}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

Fix a smooth quintic threefold in $\PP^4$. Can one find two homologous smooth curves on it whose difference generates a dense subgroup of its intermediate Jacobian? Even if one knows that the Abel--Jacobi image is dense, there need not be such a generator on purely topological grounds. For instance, the torsion points in a positive-dimensional torus are dense and each has finite orbit. There is a further difficulty with the word \emph{fix}. A statement outside a countable union of exceptional subvarieties in a parameter space can leave out every member defined over the algebraic numbers.

The starting point for this question is Clemens's theorem on the infinite rank of the Abel--Jacobi image of a very general quintic \cite[Theorem~(0.2)]{Clemens}. Voisin proved nonvanishing modulo torsion and then infinite rank for a general deformation of a nonrigid Calabi--Yau threefold \cite[Theorem~0.1]{Voisin94}, \cite[Theorem~4]{Voisin}. Her hypotheses include $H^2(X,\OO_X)=0$. Chen and Lewis proved density for a general quintic and studied dense cyclic orbits of normal functions on very general fibers of Lefschetz pencils \cite[Theorem~3.1, Corollary~3.2]{CL}. The questions of specialization to a prescribed fiber and of arithmetic properties of the coordinates are separate. We address both by varying divisors inside a fixed threefold.

\subsection{Main results}

For a smooth connected complex projective threefold $X$, let $\Lambda_X=H^3(X,\Z)(2)/\mathrm{tors}$ and $H=H^3(X,\Q)(2)$. We write the Griffiths intermediate Jacobian as
\[
 J^2(X)=H_\C/(F^0 H_\C+\Lambda_X)
          \simeq H_\R/\Lambda_X\simeq\R^{b_3(X)}/\Z^{b_3(X)}.
\]
The last identification chooses a lattice basis. The \emph{real Betti coordinates} of a point are the coordinates of any real lift in this basis. Changing the lift adds integers and changing the basis applies an invertible integer matrix. We allow signed cycles with integer coefficients and require their class in $H_2(X,\Z)$ to vanish, including its torsion part.

\begin{restatable}[Real Betti coordinates]{theorem}{mainstatement}\label{thm:main}
Let $X$ be a smooth connected complex projective threefold with $K_X\simeq\OO_X$. For every subfield $F\subseteq\C$ of finite transcendence degree over $\Q$, there is a sequence of integrally null-homologous one-cycles $Z_1,Z_2,\ldots$ on $X$ such that, for every $r\ge1$, the $r b_3(X)$ real Betti coordinates of
\[
                  \AJ_X(Z_1),\ldots,\AJ_X(Z_r)
\]
are jointly algebraically independent over $F$. If $X$ is defined over $\kk$, all $Z_i$ may be chosen over $\kk$.
\end{restatable}

The sequence may depend on $F$. For example, we can include in $F$ the coefficients of a model of $X$, the entries of a fixed absolute comparison matrix for $X$, and their complex conjugates. The assertion over $\kk$ allows the fields of definition to vary with the cycles.

\begin{corollary}[Simultaneous density]\label{cor:density}
For any distinct indices $i_1,\ldots,i_r$ in the sequence of \cref{thm:main}, the set
\[
 \big\{(\AJ_X(nZ_{i_1}),\ldots,\AJ_X(nZ_{i_r})):n\in\Z\big\}
\]
is dense in $J^2(X)^r$ in its analytic topology.
\end{corollary}
\begin{proof}
The coordinates together with $1$ are linearly independent over $\Q$. Apply Kronecker's theorem in the product torus \cite[Theorem~1.1]{CL}.
\end{proof}

\begin{corollary}[Curves of equal degree]\label{cor:curves}
For an embedding of $X$ and any finite $r$, one can take the first $r$ cycles in \cref{thm:main} to be differences $[C_i^+]-[C_i^-]$ of smooth connected curves. The two curves in each pair lie on a common smooth hypersurface section $S_i$ of $X$ and meet transversely on it. All $S_i$ have the same section degree and all $2r$ curves have the same degree. For an embedding over $\kk$ the entire construction may be taken over $\kk$.
\end{corollary}

\begin{example}[The Fermat quintic]
Take $X=\{\sum_{j=0}^4 x_j^5=0\}$. By adjunction $K_X\simeq\OO_X$. Writing $h$ for the hyperplane class, the degree-three term of $(1+h)^5/(1+5h)$ is $-40h^3$. Thus $\chi_{\rm top}(X)=-200$, and weak Lefschetz and duality give $b_3=204$. There are two smooth curves of equal degree over $\kk$ on this particular quintic whose difference has $204$ independent real coordinates over $\kk$. The search in \cref{app:search} proves computability without specifying the degrees in advance.
\end{example}

\paragraph{Independence modulo algebraic equivalence.}
For a smooth projective variety $Y$, let $\Griff^p(Y)_\Q$ denote homologically trivial codimension-$p$ cycles modulo algebraic equivalence with rational coefficients. Let $W$ be the quotient of $H$ by its largest Hodge substructure of types $(-1,0),(0,-1)$. It is nonzero since $h^{3,0}(X)=1$. Projection gives the reduced map $\redAJ_X$ on the Griffiths group with values in $W_\R/W_\Q$ as explained in \cref{sec:tools}.
\begin{theorem}[Reduced image]\label{thm:rank}
For every $X$ as in \cref{thm:main},
\[
 \dim_\Q\im\big(\redAJ_X:\Griff^2(X)_\Q\to W_\R/W_\Q\big)
   =\dim_\Q\Griff^2(X)_\Q=\aleph_0 .
\]
For $X$ over $\kk$ a countably infinite independent set of images is obtained from cycles defined over $\kk$.
\end{theorem}
Projection by a full-row-rank rational matrix preserves algebraic independence of the output. Thus \cref{thm:main} already gives the lower bound. We give a separate proof in \cref{sec:opt} yielding a uniform independence statement over $\End_{\rm HS}(W)$ for all rational vanishing classes outside one proper algebraic subset of each power of a linear system. It applies even when $h^{2,1}(X)=0$, in which case $W$ has rational dimension two.

\subsection{Overview of the proof}\label{subsec:overview}

\paragraph{A dimension equality inside $X$.}
Start with $q=h^1(X,\OO_X)=0$ and a sufficiently high complete linear system of dimension $m$. A smooth member $S$ has $h^{2,0}(S)=m$ by adjunction. A divisor on $S$ pushing to zero in cohomology comes from a Hodge vector in the vanishing part $V_S$ of $H^2(S)(1)$. Requiring a fixed real vector there to be Hodge imposes $m$ complex equations on the period flag. Thus the first step, finding the divisor, already uses as many equations as there are parameters. Even dense occurrence of these divisors leaves no evident family along which to differentiate their Abel--Jacobi images.

Voisin already constructed cycles from such vanishing divisors on sufficiently ample surfaces \cite[p.~153]{Voisin}. To study their images on a fixed $X$ we use the extension furnished by the open complement. For $q=0$ it has the form
\[
          0\to H\to H^3(X\setminus S)(2)\to V_S\to0 .
\]
Following the boundary of a relative three-chain along a loop of surfaces sweeps out a tube. The difference between the original chain and its transported chain computes exactly the corresponding translation when the boundary class is fixed. Schnell's tube theorem and irreducibility on the vanishing part then force the Zariski closure of monodromy to contain $\Hom(V_S,H)$ as translations.

\paragraph{What remains at a Hodge point.}
The orbit of a flag under the generic Mumford--Tate group contains the pure motions and these translations. At a special point the group can shrink. Goel's finiteness theorem gives one proper closed exceptional set outside which the dimension of the orbit can drop by at most the dimension of the base. The pure Hodge condition accounts for this entire drop. Losing any translation would cost an additional half of the lost rational dimension on the flag orbit. Hence the point retains \emph{all} translations. This calculation works on every finite product. A relation among the reduced images would give a rational Hodge lift fixed by the point group, but the translations move every such lift.

\paragraph{Recovering real coordinates.}
A filtered lift determines a vector only modulo $F^0H_\C$. The conjugate flag supplies the complementary equations. We put the conjugate family on a separate base and only then select paired parameters. This order gives independent translations on the two sides, even when $X$ itself is defined over $\R$. Long and Le Blanc's comparison result turns these translations into field derivatives of periods. Each derivation acts on both equations for the very same real vector, as illustrated in \cref{fig:lifts}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,every node/.style={font=\small},block/.style={draw=DarkBlue!75,fill=DarkBlue!4,rounded corners=2pt,inner sep=6pt,align=center}]
\node[block] (v) at (0,0) {one unknown\\$Dz\in P_\C$};
\node[block] (a) at (4,0.74) {original flag\\$P_\C/F^0$};
\node[block] (b) at (4,-0.74) {conjugate flag\\$P_\C/\overline{F^0}$};
\node (u) at (8.4,0.74) {$-u(\lambda)$};
\node (w) at (8.4,-0.74) {$-u'(\lambda)$};
\draw[->,thick,DarkBlue] (v.east) -- (a.west);
\draw[->,thick,DarkBlue] (v.east) -- (b.west);
\draw[->,ForestGreen,thick] (u) -- node[above,font=\footnotesize]{project} (a);
\draw[->,ForestGreen,thick] (w) -- node[above,font=\footnotesize]{project} (b);
\end{tikzpicture}
\caption{For a vanishing Hodge class $\lambda$, the two projections together identify $P_\C$ with the sum of the quotients. The two translations on the right may be chosen independently in the point group. Fixing the field of the model can remove a bounded number of directions across the entire product. Here $P=H$ when $q=0$.}
\label{fig:lifts}
\end{figure}

\paragraph{Why a fixed model suffices.}
The selected Hodge loci are locally isolated for the specified classes. The relative Hilbert scheme then places the chosen parameters in the algebraic closure of a fixed field of definition. Requiring derivations to kill this field and the prescribed field $F$ loses at most a fixed number $c_0$ of dimensions. For $r$ points this leaves at least $rb_3(X)-c_0$ independent coordinates when $q=0$. If every point contributed even one dependence, the upper bound would be $rb_3(X)-r$. Taking $r>c_0$ and then adjoining each successful block to the field proves the sequence assertion.

\paragraph{The irregular case.}
For $q>0$, the surface gains $q$ holomorphic two-forms, all accounted for by $X$. The number of pure conditions stays $m$. On the mixed side the constant term becomes $P=H/LH^1(X)(1)$, with $L$ the class of the surface. Thus the preceding argument gives \cref{cor:primitive}, with $b_3(X)-2q$ coordinates per point. By \cref{lem:abelian} one can then add the intersection with a topologically trivial line bundle whose $2q$ coordinates are independent over the field generated by everything chosen so far. This proves \cref{thm:main} and retains algebraic definitions when the original data are algebraic.

\subsection{Related results and applications}

Neitzke and Walcher \cite[\S4.1, pp.~21--22]{NW} discuss analytic density in the context of Calabi--Yau threefolds. The distinction between the domain of the full Abel--Jacobi map and its reduction matters for special members. Our cyclic density assertion uses cycles before passage to algebraic equivalence. It descends by projection to the quotient \emph{torus} by the level-one part. Our rank assertion uses the corresponding \emph{rational} quotient. Chen and Lewis explicitly distinguish the arithmetic question in \cite[Remark~3.5(ii)]{CL}.

For elliptic cubes, Shnidman and Sweeting \cite[Theorem~C]{SS} and Long \cite[Theorem~1.1]{Long} have arithmetic infinite-rank results under hypotheses on the elliptic curve. Goel \cite[Theorem~8.1(ii)]{Goel} proves infinite rank for every abelian threefold over an algebraically closed field of characteristic zero. We follow his use of reduced images and optimal subvarieties. Here the weight-zero quotient of the relevant extension varies with the surface. Computing its translations by tubes and retaining both conjugate sets of translations are the main additional steps. The arithmetic comparison results and their preprint versions are specified in \cref{sec:tools}.

The construction also gives infinitely many classes of zero-cycles modulo constants over a prescribed elliptic function field for any projective K3 surface (\cref{cor:function}). In \cref{sec:fano} we compute invariant Griffiths groups in codimension four on split cubic sevenfolds and codimension three on split quartic double fivefolds. These results address the block-coordinate actions in Favero--Iliev--Katzarkov's Conjecture~8.5 \cite{FIK}. We explain the grading discrepancy in their Example~8.4 and distinguish the relative block involution from the covering involution. Finally \cref{app:search} gives the algorithm over $\kk$, including the computation of all real coordinates for the independence test.

%% file: sections/02-comparison.tex
\section{Extensions, flag dimensions and comparison}\label{sec:tools}

Two consequences of finite-precision comparison enter the proof at different stages. The first gives a single algebraic exceptional set for a variation. The second supplies derivations of the periods at a chosen point. We state precisely the cases we use, after recalling how to recognize an Abel--Jacobi class in an extension. Throughout, $k=\kk\subset\C$, and unmarked (co)homology has rational coefficients.

\subsection{Three targets for cycles}

For a polarizable Hodge structure $A$ of weight $-1$ put
\[
 J_{\Q}(A)= A_{\C}/(F^0 A_{\C}+A_{\Q})
           = A_{\R}/A_{\Q}.
\]
The second description uses $A_\C=F^0 A_\C\oplus\overline{F^0 A_\C}$.
For a full lattice $\Lambda\subset A_\Q$ we write $J(A,\Lambda)=A_\R/\Lambda$ with the complex structure induced by $A_\C/F^0$. This is a compact complex torus. We use $J_\Q(A)$ only as a rational vector space.

Consider an extension $0\to A\to E\to\Q(0)\to0$. Fix a rational lift $e$ of $1$. Strictness gives a lift in $F^0 E_\C$. There is a unique $z\in A_\R$ such that
\begin{equation}\label{eq:real}
 e+z\in F^0 E_\C .
\end{equation}
Indeed, the difference between any filtered lift and $e$ determines a class in $A_\C/F^0$, where $A_\R$ maps isomorphically as a real vector space. The class of $z$ modulo $A_\Q$ identifies $\Ext^1_{\mathrm{MHS}_\Q}(\Q(0),A)$ with $J_\Q(A)$. To see this directly, the filtration on the extension is determined by the filtration on $A$ and the extra generator $e+z$ in degrees at most zero. Changing $e$ amounts to a rational translation, and the Baer sum adds filtered lifts above $1$. In particular the extension splits over $\Q$ exactly when $1$ has a rational Hodge lift.

For a smooth projective variety $Y$, let $A=H^{2p-1}(Y)(p)$. An integrally null-homologous cycle $Z$ of codimension $p$ gives an integral Abel--Jacobi class in $J(A,H^{2p-1}(Y,\Z)(p)/\mathrm{tors})$. Its rational class is obtained from the sequence for the support $D=|Z|$,
\begin{equation}\label{eq:support}
 0\to A\to H^{2p-1}(Y\setminus D)(p)
 \to \ker\big(H_D^{2p}(Y)(p)\to H^{2p}(Y)(p)\big)\to0,
\end{equation}
by pullback along the vector of multiplicities of $Z$. Indeed in degree $2p$ the support group has basis the irreducible components, and in degree $2p-1$ it vanishes. One may discard their singularities and pairwise intersections by purity in codimension at least $p+1$, then apply the Thom isomorphism. We use the filtered lift minus the Betti lift convention, choosing the corresponding overall sign for Abel--Jacobi. For the identification with integration on a bounding chain see \cite[Proposition~1.2 and \S1.3]{Zhang}; see also \cite[\S8.1]{Goel}. The sign has no effect on our independence assertions.

Let $A_\lev$ be the sum of the rational Hodge substructures of $A$ of types $(-1,0),(0,-1)$. Correspondences act functorially on Abel--Jacobi classes with the indicated twists. In the integration description one transports a bounding chain by the correspondence and pairs it with test forms by the transposed correspondence. In particular a difference of fibers over two points of a smooth projective curve $C$ is obtained from a degree-zero divisor by a map through $H^1(C)(1)$. Such differences generate algebraic equivalence to zero, and their images lie in the level-one part. Thus projection defines
\[
 \redAJ_Y:\Griff^p(Y)_\Q\longrightarrow J_\Q(A/A_\lev).
\]
We use no converse to this vanishing statement. For our threefold $X$, write
\begin{equation}\label{eq:targets}
 H=H^3(X)(2),\qquad H_L=L H^1(X)(1),\qquad P=H/H_L,\qquad W=H/H_\lev ,
\end{equation}
where $L$ is cup product with the class of a very ample divisor, with the twists indicated by source and target. The rational Lefschetz decomposition identifies $P$ with the primitive summand. Since $H_L\subset H_\lev$, semisimplicity gives $W=P/P_\lev$. The open complements below detect $P$, algebraic equivalence is tested in $W$, and density is asserted in the torus of $H$.

\subsection{The two arithmetic inputs}\label{subsec:inputs}

We use finite lists of the following systems over a smooth connected quasi-projective base over $k$. Take a smooth affine morphism of relative dimension $j$ with a smooth projective relative compactification and relative simple normal crossings boundary. Use the \emph{whole} $j$th cohomology of the fibers with a Tate twist, and allow an extra Tate line. The Betti lattice modulo torsion, algebraic filtered de Rham bundle with connection, and dyadic realization after descent to a number field are those of the family. These are the unit-coefficient generators of OpenAI \cite[Definitions~6.4, 6.5 and 6.7, Proposition~10.1]{EZ}. The coefficient system is the unit on a point. We will only need $j=3$ for moving complements.

For an irreducible locally closed complex input $T$, let $M_T$ be the joint generic Mumford--Tate group in a flat marking on a smooth branch. Thus it is the group at a very general point on the branch. For its Hodge flag $\mathcal F$ put
\[
 d(T)=\dim_\C M_T(\C)\mathcal F,\qquad e(T)=d(T)-\dim T.
\]
For a point $x$ write $M_x,d(x)$ for the corresponding point invariants. We use the following facts from \cite[Lemmas~6.2--6.3]{EZ} and \cite[Lemma~2.1]{Goel}. In compatible markings the flags on the branch lie in one generic orbit, the point group is contained in the generic group, and the identity component of the Zariski closure of geometric monodromy is contained in the generic group. The orbit dimension is the codimension of $F^0$ in the complexified Lie algebra with its induced filtration. These dimensions are unchanged by dominant pullback. In particular all computations may be made after passing to a connected finite \'etale cover trivializing the lattice modulo four. For a singular subvariety use its smooth locus, and lift to a resolution when comparing branches. The number $d(T)$ can be much larger than the rank of the period map.

An irreducible nonempty relatively closed $Z\subseteq T$ is \emph{optimal} if $e(Z)<e(Y)$ for every irreducible relatively closed $Y$ with $Z\subsetneq Y\subseteq T$.
\begin{theorem}[Goel {\cite[Theorem~2.2, v2]{Goel}}]\label{thm:optimal}
For the systems above and any such $T$ there are only finitely many optimal subvarieties, including those of dimension zero. The input $T$ may have arbitrary complex coefficients.
\end{theorem}
The version for complex inputs is important even for a family originally defined over $k$. We use the finiteness assertion alone. Its application requires no effective list of optimal subvarieties.

\begin{corollary}\label{cor:open}
There is a proper closed subset $Z_T\subsetneq T$ such that, for every $x\notin Z_T$ and every irreducible relatively closed $Y\subseteq T$ through $x$,
\begin{equation}\label{eq:opt}
 d(Y)-\dim Y\ \ge\ d(T)-\dim T .
\end{equation}
This also holds for a Hodge subquotient of a tensor construction on the restricted systems.
\end{corollary}
\begin{proof}
Take the union of all proper optima. Among the enlargements of $Y$ including $Y$ itself, minimize the integer $e$, bounded below by $-\dim T$, and break ties by maximizing dimension. This gives an optimum. If $x$ avoids the union it must be $T$. For a subquotient $V$ of a system of tensors on $U$, adjoining $V$ to $U$ leaves its flag dimension unchanged. The increment $d_{U\oplus V}-d_V$ cannot increase under restriction by \cite[Lemma~2.1]{Goel}. Thus every $V$-optimum is a $U$-optimum.
\end{proof}

For the second input, take a smooth integral affine base $Y/k$ and a $k$-generic complex point $y$, meaning that its $k$-Zariski closure is $Y$. Work on a level cover as above, with a flat Betti marking and an algebraic de Rham frame over $k$. Let $c$ be the local Betti-to-de Rham comparison matrix. For a field derivation $D\in\Der_k(\C,\C)$ put
\begin{equation}\label{eq:delta}
 \Delta_y(D)=c(y)^{-1}\big(D(c(y))-dc_y(Dy)\big).
\end{equation}
Here $Dy$ is the tangent vector obtained by differentiating algebraic coordinates, $D(c(y))$ differentiates complex numbers, and $dc_y$ is the analytic differential.
\newpage
\begin{theorem}[Long and Le Blanc {\cite[\S2, Proposition~3.1]{LL}}]\label{thm:LL}
In the preceding setting the image of $\Delta_y$ contains $\Lie(M_Y)_\C$.
\end{theorem}
We need only the inclusion for $\Lie(M_y)_\C$, a subspace of this Lie algebra. The following consequence keeps track of the cost of fixing extra numbers.
\begin{lemma}\label{lem:cost}
Suppose a subfield $K\subseteq\C$ containing $k$ has transcendence degree $c_0<\infty$ over $k$, and $y\in Y(K)$. Let $U\subseteq\Lie(M_y)_\C$ be a complex vector subspace. A subspace of $U$ of codimension at most $c_0$ consists of $u$ for which there is a $D\in\Der_K(\C,\C)$ with $D(c(y))=c(y)u$.
\end{lemma}
\begin{proof}
On $\Delta_y^{-1}(U)$ impose the $c_0$ complex linear conditions that $D$ kill a transcendence basis of $K/k$. Separability implies $D|_K=0$, so $Dy=0$. The image loses at most $c_0$ dimensions under these restrictions, by \cref{thm:LL}.
\end{proof}

\paragraph{Role of arithmetic tensor geometry.}
Both inputs use the finite-precision comparison theorem of OpenAI \cite[Theorem~7.6 and \S13.1]{EZ}, whose arithmetic transport argument invokes the adelic theorem for tensors \cite[Theorem~A.1]{Adelic}. Specifically, part~(ii) of the comparison theorem gives a submersion on a low-complexity residue locus at a representative with gap on the comparison graph. With $\sigma$ an independent frame, the form $(c^{-1}\sigma)^{-1}d(c^{-1}\sigma)=\sigma^{-1}\nabla\sigma$ is algebraic. Its value on a field tangent vector at $(y,c(y))$ is \eqref{eq:delta}. Passing from the representative to an ordinary complex point requires the constant-rank and group arguments in \cite[Lemma~2.1, Proposition~3.1]{LL}. The submersion alone says nothing about the restriction of this form to tangent vectors of the comparison graph, on which it vanishes. Goel uses the comparison bounds and submersion for finiteness over $k$ and a common-section argument on relative powers for arbitrary complex inputs \cite[\S\S2.1--2.3]{Goel}. We invoke these preprint theorems in their stated geometric settings. The exact period algorithm used in \cref{app:search} is a separate result.

%% file: sections/03-surfaces.tex
\section{Moving surfaces inside a fixed threefold}\label{sec:surfaces}

Fix $X$ as in \cref{thm:main}, with a very ample divisor $D$. Put
\[
 \LL=\OO_X(nD),\qquad B=|\LL|_{\sm},\qquad m=h^0(X,\LL)-1,
 \qquad q=h^1(X,\OO_X).
\]
We take $n$ sufficiently large depending only on $(X,D)$ and use $L=c_1(\LL)\cup-$ in \eqref{eq:targets}. For the assertions over $k$ we choose $D$, the embedding and the basis of the linear system over $k$ from the outset. For $s\in B$ let $j_s:S_s\hookrightarrow X$ denote the corresponding smooth surface. There are two features of this family that we need together. Extra divisor classes occur densely, and the Zariski closure of monodromy on the open complements can translate \emph{every} lift of a nonzero vanishing class in all primitive directions.

\subsection{The residue extension}\label{subsec:residue}

Write $S=S_s$, $j=j_s$ and define
\[
 V_s=\ker\big(j_*:H^2(S)(1)\to H^4(X)(2)\big),\qquad
 E_s=H^3(X\setminus S)(2).
\]
The projection formula and hard Lefschetz identify $V_s$ with the orthogonal complement of $j^*H^2(X)(1)$ on $S$. It is primitive on $S$. By weak Lefschetz, $H^1(S)=j^*H^1(X)$, so $j_*H^1(S)(1)=H_L$. The residue sequence gives an extension of variations
\begin{equation}\label{eq:extension}
 0\longrightarrow P\longrightarrow \EE
   \xrightarrow{\Res}\VV\longrightarrow0 ,
\end{equation}
with $P$ constant of weight $-1$ and $\VV$ of weight zero. The complement is affine, being the intersection of the embedded $X$ with the complement of a hyperplane.

Call $s$ a Noether--Lefschetz point if $V_{s,\Q}$ contains a nonzero vector of type $(0,0)$. Write $\mathcal N\subset B$ for the set of such points. By the $(1,1)$ theorem and the rational orthogonal decomposition, this is exactly a jump in Picard number relative to $X$. In fact the integral restriction on $H^2$ has torsion-free cokernel by the integral Lefschetz theorem (the relative group $H^3(X,S,\Z)$ is torsion-free since $H_2(X,S,\Z)=0$). Together with $\Pic^0(X)\simeq\Pic^0(S)$ this also gives the formulation by surjectivity of restriction on Picard groups.

\begin{lemma}\label{lem:cycle}
For a nonzero rational Hodge vector $\lambda\in V_s$, there is a divisor $D_\lambda$ with rational coefficients on $S$ with class $\lambda$. The pullback of \eqref{eq:extension} by $1\mapsto\lambda$ represents the projection of $\AJ_X(j_*D_\lambda)$ to $J_\Q(P)$. This projection depends only on $\lambda$. A positive integral multiple of $D_\lambda$ is integral with integrally null-homologous pushforward.
\end{lemma}
\begin{proof}
Clear denominators and apply the Lefschetz $(1,1)$ theorem. The pushed class is zero over $\Q$, so further multiplication by the order of its torsion class in $H^4(X,\Z)$ suffices. For this integral cycle, restriction from the complement of its support to $X\setminus S$ maps \eqref{eq:support} to \eqref{eq:extension}. On the left it gives $H\to P$. On the right the map on supports sends each curve to its divisor class on $S$ by the Thom isomorphism. Pull both rows back along the indicated classes and push the first kernel out to $P$. The map of extensions is now the identity on both ends and hence an isomorphism. Divide by the integer used above. This also proves independence of the divisor representative, including when $\Pic^0(S)$ is positive dimensional. Compare \cite[(10)--(13)]{Zhang}.
\end{proof}

\subsection{The pure variation and its Noether--Lefschetz locus}\label{subsec:pure}

\begin{proposition}\label{prop:pure}
For all sufficiently large $n$, the period map of $\VV$ has rank $m$, and
\[
 \dim V_s^{1,-1}=m,\qquad
 \dim V_s^{0,0}=\tfrac23 n^3 D^3+O(n).
\]
The connected algebraic monodromy and the generic Mumford--Tate group of $\VV$ are both $\SO(V_s)$ for the intersection form. The set $\mathcal N$ is analytically dense in $B$.
\end{proposition}

\begin{proof}
\proofstep{Hodge numbers.}
A nowhere vanishing three-form identifies $K_S$ with $\LL|_S=N_{S/X}$. The sequence
$0\to\OO_X\to\LL\to j_*K_S\to0$ and Kodaira vanishing give $h^{2,0}(S)=m+q$. Serre duality gives $h^{2,0}(X)=q$, leaving exactly $m$ such directions on the vanishing part. Moreover,
\[
 m=\tfrac16 n^3D^3+O(n),\qquad
 \chi_{\rm top}(S)=\int_X c_1(\LL)\big(c_2(X)+c_1(\LL)^2\big)
                 =n^3D^3+O(n)
\]
by Riemann--Roch and the normal sequence. Since $b_1(S)=b_1(X)$, subtracting the two outer types and the fixed cohomology gives the asserted middle dimension. Let $l=\dim V_s^{0,0}$. We keep the sign of the untwisted intersection form throughout. Changing the sign for a weight-zero polarization has no effect on the orthogonal group. The form on $V_s$ has signature $(2m,l)$ by the Hodge index theorem and Hodge--Riemann relations.

\proofstep{Period rank.}
We check that vector fields on $X$ do not remove any of the $m$ directions. Serre duality and Serre vanishing give $H^i(X,T_X\otimes\LL^{-1})=0$ for $i=0,1$, so every section of $T_X|_S$ extends uniquely. Consider
\begin{equation}\label{eq:vector}
 H^0(T_X)\longrightarrow H^0(N_{S/X})
      \xrightarrow{\partial} H^1(\OO_X).
\end{equation}
The composite is contraction with $c_1(\LL)$ up to sign. In local equations $s_i=g_{ij}s_j$ for $S$, applying a vector field $v$ and forming the connecting cocycle gives $v(g_{ij})/g_{ij}$. Contraction with the three-form identifies \eqref{eq:vector} with cup product $H^{2,0}(X)\to H^{3,1}(X)$, an isomorphism by hard Lefschetz. On the other hand $T_s B$ identifies with $\ker\partial$. Thus $T_sB$ meets the image of $H^0(T_X|_S)$ trivially, so its Kodaira--Spencer map to $H^1(T_S)$ is injective. Green's local Torelli theorem \cite[Theorem~0.1 and (0.2)]{Green} applies to every smooth sufficiently ample section of a smooth projective variety of dimension greater than two. It detects these deformations in the differential on $H^2(S)$. The restricted summand from $X$ is constant, hence all $m$ directions are detected on $V_s$.

\proofstep{Monodromy.}
Use the embedding by the complete system and the full open base $B$. The vanishing spheres of a Lefschetz pencil span $V_s$ and are conjugate up to sign under monodromy \cite[pp.~8--9]{Schnell}. The meridians of the discriminant generate the group of monodromy transformations and act by Picard--Lefschetz reflections. These assertions apply since $V_s\ne0$ and the dual variety is then a hypersurface \cite[Lemma~3]{Schnell}. The complex representation is irreducible. A nonzero invariant subspace has a vector pairing nontrivially with some sphere, by nondegeneracy. Subtracting its reflection gives the sphere, hence its entire orbit. Deligne's reflection criterion \cite[Theorem~3.1]{CT} now gives finiteness or Zariski density in the orthogonal group. A finite group would preserve a positive definite real form by averaging. Complex irreducibility makes invariant forms proportional, contradicting the signature. The connected closure is therefore $\SO(V_s)$. The weight-zero polarization is a Hodge tensor, so containment of connected monodromy and connectedness of the Mumford--Tate group give the same group for the generic Hodge structure.

\proofstep{Density at equality.}
Use the saturated integral vanishing lattice and pass to a finite level cover if needed. The group $\SO(V_s)$ is $\Q$-simple up to finite center and equals its derived group for our large ranks. Choose a rational vector $\lambda$ of negative square. In the period domain the condition that $\lambda$ be of type $(0,0)$ requires the positive isotropic $m$-plane $F^1$ to be contained in $\lambda^\perp_\C$. Such planes exist in the chosen component by the signature, or by carrying a real negative unit vector at the reference flag to a scalar multiple of $\lambda$ by the identity component. The condition has complex codimension $m$. Indeed at such a flag the operators $\lambda\wedge v$ with $v\in V^{-1,1}$ move $\lambda$ modulo $F^0$ by $(\lambda,\lambda)v$, up to sign, and the target has dimension $m$.

The connected domain fixing $\lambda$ has generic group $\SO(\lambda^\perp)$. To verify this, the Hodge circle acts nontrivially on $\lambda^\perp$, and its conjugates under $\SO(\lambda^\perp)(\R)^\circ$ generate a Zariski-dense group by simplicity of the complex Lie algebra. For any proper rational algebraic subgroup the condition that it contain the conjugated circle is closed real analytic with empty interior, by this generation and analytic continuation. There are countably many such subgroups, so Baire gives a point with the asserted group. This produces a strict Hodge subdatum of codimension $m$. Its admissibility inequality in \cite[Definition~1.8]{KU} holds with equality, since the period image has dimension $m$. Khelifa and Urbanik \cite[Theorem~1.9(i)]{KU} give analytic density of the Hodge locus of this type. Each rational conjugate fixes a nonzero rational vector. Descending from level gives density in $B$.
\end{proof}

\paragraph{The case $q=0$.}
There is also a direct way to see the source of the Hodge points in this case. By Voisin \cite[Proposition~2]{VoisinInt}, for a general sufficiently ample $S$ the Kodaira--Spencer contraction with some $(1,1)$ class maps $H^0(N_{S/X})$ onto $H^2(\OO_S)$. Both dimensions are $m$. The classes from $X$ have zero contraction, and the nonvanishing determinant on the vanishing $(1,1)$ space is nonzero somewhere on its real form. Locally the equation $v\bmod F^0 V_t=0$ then has invertible derivative in $t$ at this real solution. The real implicit function theorem gives a submersion from nearby real vectors to parameters, since $V_\R\to V_\C/F^0$ is onto. Rational vectors give dense solutions in a nonempty open set. For general $q$ we will need neither this contraction criterion nor transversality at the selected rational classes.

\subsection{From tubes to all translations}\label{subsec:tubes}

At a base surface let $V=V_s$, $E=E_s$, and let $N$ be the full algebraic monodromy group of $E$. Its kernel on $V$ fixes the constant $P$ pointwise. Hence an element of this kernel is a translation $e\mapsto e+u(\Res e)$ for a unique $u\in\Hom_\Q(V,P)$.

\begin{proposition}\label{prop:tubes}
The kernel of $N\to\GL(V)$ is the entire vector group $\Hom(V,P)$.
\end{proposition}
\begin{proof}
The kernel $U$ is a closed subgroup of a vector group in characteristic zero, hence a vector subspace contained in $N^\circ$. Under conjugation it is a submodule of $P\otimes V^\vee$ with the action on the second factor alone. The action there is absolutely irreducible by the reflection argument, with reductive algebraic closure. Thus $U=P'\otimes V^\vee$ for a rational subspace $P'\subseteq P$. It remains to show that no constant direction is missed.

By Poincar\'e--Lefschetz duality the underlying sequence of \eqref{eq:extension}, suppressing a common twist $(-1)$ on homology, is
\[
 0\longrightarrow H_3(X)/j_*H_3(S)\longrightarrow H_3(X,S)
       \xrightarrow{\partial} H_2(S)_{\van}\longrightarrow 0.
\]
Here the first term identifies with $P$ after twisting, by exactly the Gysin calculation preceding \eqref{eq:extension}. Suppose $g\in\pi_1(B,s)$ fixes $\lambda\in H_2(S)_{\van}$. Choose a relative chain $c$ with boundary $a$ representing $\lambda$. Then
\begin{equation}\label{eq:prism}
 (g-1)[c]=\tau_g(\lambda)\qquad\text{in }H_3(X)/j_*H_3(S)
\end{equation}
with the trace orientation. Indeed lift the motion of $S$ to an ambient isotopy of $X$ with end map $h$, and let $K$ denote the prism operator, $\partial K+K\partial=h_*-1$. Choose a three-chain $b$ in $S$ with $\partial b=h_*a-a$. The closed chains $h_*c-c-b$ and $Ka-b$ differ by $\partial Kc$. The latter is the swept cycle closed up in $S$, precisely the tube. Changing $b$ costs an element of $j_*H_3(S)$, and changing the relative lift adds a class in the constant kernel, killed by $g-1$.

If $P'\ne P$, take the quotient of the local system by $P'$ as rational representations. Its action factors through the reductive image on $V$, since $U$ acts trivially there. Complete reducibility supplies an equivariant splitting. For any $\lambda$ fixed by $g$ its split lift is fixed, so \eqref{eq:prism} maps to zero in $P/P'$ for every such pair. By Schnell's theorem \cite[(3), Theorem~1]{Schnell}, these tubes together span $H_3(X)/j_*H_3(S)$ over $\Q$ whenever $V\ne0$. This contradiction proves the assertion. No Hodge property of $P'$ is needed.
\end{proof}

We use tubes for all invariant pairs $(g,\lambda)$. Results about a single primitive vanishing cycle, such as \cite[Theorem~0.3]{ZhangTube} for smooth hypersurfaces of degree at least three in $\PP^4$, would impose different hypotheses.

%% file: sections/04-specialization.tex
\section{Specialization without loss of translations}\label{sec:opt}

Take $T=\prod_{i=1}^a B_i$, where each factor is $B$ or the parameter space $\overline B$ for the complex conjugate data. Here and below a bar on a variety denotes conjugation of its equations. For the moment all parameters are independent. Use the joint variation $\bigoplus_i\EE_i$ with a Tate line, and write $P_i,V_i$ for the corresponding spaces. We will choose one exceptional set before choosing any of the rational vectors.

\begin{proposition}\label{prop:keep}
There exists a proper closed algebraic subset $Z_T\subsetneq T$ with the following property. Suppose $x=(s_i)_i\notin Z_T$ and each $s_i$ is a Noether--Lefschetz point. The following assertions hold.
\begin{enumerate}
\item\label{it:trans} The kernel of $M_x$ on the joint weight gradeds is the whole group
\begin{equation}\label{eq:trans}
 U=\bigoplus_{i=1}^a\Hom(V_i,P_i).
\end{equation}
\item\label{it:isolated} In each factor the space of rational vanishing Hodge vectors is a line, and the local Hodge locus of any nonzero vector on it is isolated at $s_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{The arithmetic model.}
Choose a field finitely generated over $k$ containing equations for $X$, the embedding, the chosen linear system with its basis and the conjugate data. Spread the data out over a smooth integral model over $k$. After shrinking, the ambient families are smooth projective threefolds, with relative embeddings and smooth universal sections on the relevant parameter opens. Form the product of the parameter opens relative to the fixed model. Each complement is affine over the parameter space, locally given by a hyperplane complement in a relative projective embedding. Its smooth projective compactification has one smooth relative boundary divisor. Thus the joint triples are exactly of the type in \cref{subsec:inputs}. The given complex fiber $T$ is an irreducible locally closed input, whether or not $X$ descends to $k$. Apply \cref{cor:open} to get $Z_T$. In particular
\begin{equation}\label{eq:lower}
 d(T)-d(x)\le am\qquad (x\notin Z_T).
\end{equation}
The exceptional set comes from the full complements. We need no arithmetic realization of a projector to $W$.

\proofstep{The mixed contribution.}
Let $d_\gr$ be the flag dimension for the joint weight gradeds. For $A=T$ or a point, denote the kernel on the gradeds by $U_A$. All summands are preserved, and the only two weights in each $E_i$ are $-1,0$. Thus $U_A$ is a vector subgroup of \eqref{eq:trans}. Loops in each factor act trivially on the others. By \cref{prop:tubes} and containment of connected monodromy, $U_T=U$. Similarly the projection of generic monodromy to the gradeds contains each $\SO(V_i)$ acting separately. These conclusions depend only on the connected closures and survive on level.

The group maps onto the Mumford--Tate group of the gradeds by Tannakian duality. At the defining Hodge structure, the induced exact sequence of Lie algebras is strict for the Hodge filtration, since all three Lie spaces are stable under the Hodge action. The kernel embeds as a Hodge substructure in the sum of $\Hom(V_i,P_i)$ of pure weight $-1$. Its $F^0$ has half its dimension. Taking codimensions of $F^0$ therefore gives
\begin{equation}\label{eq:split}
 d(A)=d_\gr(A)+\tfrac12\dim U_A .
\end{equation}
For $T$ this can be computed at a very general point. The generic orbit dimensions at the flag of $x$ are the same.

\proofstep{The pure contribution.}
Choose any nonzero rational vanishing Hodge vector $\lambda_i$ in each coordinate. The point group fixes them. Its graded orbit lies in the incidence locus
\begin{equation}\label{eq:incidence}
 \lambda_i\bmod F^0V_{i,\C}=0\qquad(1\le i\le a).
\end{equation}
On the generic graded orbit the differential of these conditions at the flag of $x$ has rank $am$. Each $\lambda_i$ has strictly negative square. The operator
$w\mapsto(\lambda_i,w)v-(v,w)\lambda_i$ for $v\in V_i^{-1,1}$ moves it by $(\lambda_i,\lambda_i)v$. The separate orthogonal groups allow all these motions at once. It follows that $d_\gr(T)-d_\gr(x)\ge am$. With \eqref{eq:lower} and \eqref{eq:split} this gives
\[
 am\ \ge\ d(T)-d(x)
     \ \ge\ am+\tfrac12(\dim U-\dim U_x).
\]
As $U_x\subseteq U$, equality holds throughout and $U_x=U$. Two independent rational Hodge classes in any one factor could be made orthogonal over $\Q$ by negative definiteness. Applying the same operators to both gives another $m$ independent conditions, which is impossible.

\proofstep{Isolation.}
If a chosen vector has a positive-dimensional Hodge germ, clear its denominators. The component of the space of integral Hodge classes containing a positive-dimensional branch has finite algebraic projection to the factor, by \cite[Theorem~1, Corollary~2]{BPS} applied on a smooth compactification. Use the component through the specified lift, fixing all other factors. Its image gives an irreducible closed $Y\subseteq T$ through $x$ of positive dimension. On this component the chosen vector is tautological, so in compatible markings the generic group fixes every chosen vector. Computing after dominant pullback to a smooth open of the component avoids any ambiguity of branches. The same pure calculation gives $d_\gr(Y)\le d_\gr(T)-am$, and the mixed contribution is at most $\dim U/2$. Hence $d(Y)-\dim Y<d(T)-am$, contrary to \eqref{eq:opt}.
\end{proof}

\begin{corollary}[Typical isolated points]\label{cor:typical}
Outside a proper closed subset of $B$, every Noether--Lefschetz point has Picard number $\rank\NS(X)+1$ and is isolated in the Hodge locus of each of its nonzero rational vanishing classes. It is a typical special point for $\VV$ in the numerical sense of \cite[Definition~2.5]{Mason}. Such points are analytically dense.
\end{corollary}
\begin{proof}
For $a=1$ the proof gives $d_\gr(B)-d_\gr(s)=m$. To compare with typicality for $V$ alone, we remove the other graded factors. The drop for $V$ is at least $m$ by \eqref{eq:incidence} and at most $m$ by \cref{cor:open} applied also to $V$, after enlarging the exceptional set. No positive-dimensional subvariety through $s$ can have the same generic group as $s$ for $V$, since it would violate \eqref{eq:opt} for $V$. Hence the point is special. The drop equals the period dimension of $B$ by \cref{prop:pure}, giving the numerical equality for typicality. Density follows from that proposition since a proper algebraic subset is nowhere dense.
\end{proof}
This treats the isolated case raised in \cite[Remark~3.6]{Mason} in the range considered there. For $q=0$ removing the constant part of surface cohomology after twisting removes only Tate vectors and preserves the flag dimensions and special loci. The argument uses finiteness including zero-dimensional optima.

\subsection{Fields of definition of the selected surfaces}\label{subsec:descent}

\begin{lemma}\label{lem:descent}
Let $K\subset\C$ be algebraically closed and let the embedded threefold and linear system be defined over $K$. Suppose the local Hodge locus of a rational vanishing vector $\lambda\ne0$ is isolated at $s$. Then $s\in B(K)$, and the integral multiple and divisor in \cref{lem:cycle} can be chosen over $K$.
\end{lemma}
\begin{proof}
Represent an integral multiple of $\lambda$ by a line bundle on $S_s$ and twist by a sufficiently high power of the ambient hyperplane bundle to obtain an effective Cartier divisor. Use its point on the relative Hilbert scheme of the universal surfaces over $B$, for the fixed Hilbert polynomial. On a neighborhood in the Cartier open the universal line bundle has locally constant topological Chern class in a flat marking. Subtracting the fixed twist, the image of this neighborhood lies locally in the Hodge locus of $\lambda$, hence maps to $s$. An irreducible component through the Hilbert point therefore maps constantly to $s$, since a nonempty analytic open in that component is Zariski dense. The component descends to $K$, as $K$ is algebraically closed, and its nonempty Cartier open has a $K$-point. This gives $s\in B(K)$. On that open the surface is fixed, and connectedness preserves the Chern class. Undo the twist and kill the possible torsion of the pushforward as in \cref{lem:cycle}.
\end{proof}

\subsection{Reduced independence on the original product}\label{subsec:rank}

There is a consequence of \cref{prop:keep} that uses no derivations. The structure $W$ is simple. In a decomposition into simple rational Hodge structures only one constituent can contain the one-dimensional $(3,0)$ space before twisting. Every other constituent would be level one. The division algebra $K_W=\End_{\mathrm{HS}}(W)$ acts faithfully on that line, so $K_W$ is a number field. It acts on $J_\Q(W)$ whether or not its elements are induced by correspondences.

\begin{theorem}\label{thm:uniform}
For every $r\ge1$ there is a proper closed $Z_r\subsetneq B^r$ such that, for every $(s_1,\ldots,s_r)\in\mathcal N^r\setminus Z_r$ and every choice of nonzero rational vanishing Hodge classes $\lambda_i$, the classes
\[
  \redAJ_X(j_{s_i*}D_{\lambda_i})\in J_\Q(W)\quad(1\le i\le r)
\]
are linearly independent over $K_W$.
\end{theorem}
\begin{proof}
Use $Z_T$ of \cref{prop:keep} for $T=B^r$. Suppose $a_i\in K_W$ give a relation, some $a_j\ne0$. At the point $x$ pull the sum of \eqref{eq:extension} back by $1\mapsto(\lambda_i)$, and push out by
\[
 P^r\longrightarrow W,\qquad (p_i)\longmapsto\sum_i a_i\,\pi_W(p_i),
 \qquad \pi_W:P\longrightarrow W.
\]
These are constructions inside the category of Hodge structures generated by the fibers. In particular the copies of $P$ are identified by Hodge morphisms, and all $a_i$ commute with the point group. By \cref{lem:cycle} the resulting extension splits rationally. A rational Hodge lift of $1$ would have to be fixed by $M_x$. Yet the translation supported at $j$ changes any lift by $a_j\pi_W(u_j(\lambda_j))$, which ranges over $W\ne0$ by \cref{prop:keep}. This is impossible.
\end{proof}

Equivalently, any such relation cuts the translation kernel by at least $\dim W$ since it forces $\sum_i a_i\pi_W(u_i(\lambda_i))=0$. By \eqref{eq:split} the point orbit would then have dimension at most
\[
 d(B^r)-rm-\tfrac12\dim W.
\]
Even for a rigid threefold the last term costs one complex dimension. The $rm$ pure conditions include the factors with $a_i=0$. This explains why no union over possible coefficients or Hodge vectors is needed.

\begin{proof}[Proof of \cref{thm:rank}]
The dense set $\mathcal N^r$ meets the complement of $Z_r$ for every $r$. The resulting independent images give the lower bound for both dimensions. Over $k$ use \cref{lem:descent}. For the upper bound, each Hilbert polynomial gives finitely many components of the Hilbert scheme. The fundamental cycles in a connected flat family are algebraically equivalent. As there are countably many polynomials, all cycle classes modulo algebraic equivalence span a space of at most countable dimension. This applies in any codimension and will also be used for Fano varieties.
\end{proof}

%% file: sections/05-coordinates.tex
\section{Two conjugate flags and one real splitting}\label{sec:coordinates}

We now pass from linear independence in a quotient to algebraic independence of real numbers. The object whose entries we differentiate is a splitting of the entire residue sequence. This lets us make a uniform statement before choosing the divisor classes.

\subsection{A matrix on each surface}

Fix a rational linear section $s_\Q:V_s\to E_s$ of \eqref{eq:extension}. There is a unique section $s_\R$ over $\R$ in the category of real mixed Hodge structures. Indeed, pull
$\Hom(V_s,E_s)\to\End(V_s)$ back along the Hodge vector $\id_{V_s}$. Its kernel $A_s=\Hom(V_s,P)$ is pure of weight $-1$, so \eqref{eq:real} applies. Put
\begin{equation}\label{eq:xi}
 \Xi_s=s_\R-s_\Q\in A_{s,\R},\qquad
 b_0=\dim_\Q P=b_3(X)-2q,\qquad h=b_0\dim_\Q V_s .
\end{equation}
In rational bases $\Xi_s$ has $h$ real entries. Changing the bases and $s_\Q$ acts by an invertible rational affine transformation. Evaluation at a rational Hodge vector $\lambda$ gives the real representative in \eqref{eq:real} of the primitive projection in \cref{lem:cycle}. This is the splitting underlying the topological Abel--Jacobi map of \cite[\S1.3]{Zhang}.

\begin{theorem}\label{thm:matrices}
Fix $r\ge1$ and a field $F\subseteq\C$ of finite transcendence degree over $\Q$. In $B^r\times\overline B^{\,r}$ there is a proper closed algebraic subset $Z_{r,F}$ such that, for every
\[
 (s_1,\ldots,s_r,\bar s_1,\ldots,\bar s_r)\notin Z_{r,F},
 \qquad s_i\in\mathcal N,
\]
all $rh$ entries of the matrices $\Xi_{s_i}$ are jointly algebraically independent over $F$. Such paired tuples are Zariski dense. The exceptional set may also be chosen to enforce \cref{prop:keep}.
\end{theorem}

\begin{proof}
\proofstep{Choice of paired points.}
Write $T_r=B^r\times\overline B^{\,r}$. For $\mathbf s=(s_i)\in\mathcal N^r$ let $x=(\mathbf s,\overline{\mathbf s})$. These $x$ are Zariski dense in $T_r$. Indeed, by \cref{prop:pure} their analytic closure contains the conjugation graph. In coordinates near any point of this graph a holomorphic function vanishing on it has a power series vanishing after $w=\bar z$. Uniqueness of the real analytic expansion in $z,\bar z$ makes all coefficients zero. Since $T_r$ is irreducible, the density follows. We may thus impose $x\notin Z_{T_r}$ from \cref{prop:keep}. While choosing the points we use the graph, whereas the computation of monodromy in that proposition takes place on the entire algebraic product.

\proofstep{A fixed field for a varying number of surfaces.}
Let $K$ be the algebraic closure in $\C$ of the compositum of $kF$ with the field generated by the fixed data for $(X,D,n)$, their chosen coordinates and their conjugates. Write $c_0=\trdeg_k K$. The integer $c_0$ is independent of $r$. By \cref{prop:keep,lem:descent} all the surface parameters in $x$ belong to $K$. This is why isolation, even without infinitesimal transversality, suffices.

In the arithmetic model of \cref{prop:keep} take the point $y$ recording both the fixed parameters and $x$. Replace the base by a smooth affine open of its irreducible $k$-Zariski locus containing $y$. Such an open exists since $y$ is $k$-generic there. Pass to a connected finite \'etale level cover and lift $y$; it remains $k$-generic and $K$-valued. On this base the complements still satisfy the hypotheses of \cref{thm:LL}. The point group is intrinsic to the marked fibers. In particular its Lie algebra still contains the complexification of \eqref{eq:trans} for \emph{all $2r$ factors}, regardless of the monodromy of the smaller base.

Choose rational flat bases adapted to the weights and algebraic de Rham frames over $k$ near $y$ adapted to the weight filtration and residue quotients, using the algebraic Gysin and residue sequence. By \cref{lem:cost}, on a linear subspace of codimension at most $c_0$ of the full translation space we can realize
\begin{equation}\label{eq:Dc}
 D|_K=0,\qquad D(c)=cu,\qquad
 u=(u_1,\ldots,u_r,u'_1,\ldots,u'_r)
\end{equation}
for the joint comparison matrix $c=c(y)$. The de Rham flags at $y$ are defined over $K$, and these derivations kill the comparison matrices of the weight gradeds. In fact $u$ vanishes on the gradeds and $Dy=0$. We make no assumption about commutation of $D$ with complex conjugation.

\proofstep{Identifying the two systems.}
For the $i$th pair, identify the rational Betti spaces of the conjugate variety with the original ones by pullback under topological complex conjugation. On a twist $(j)$ include the factor $(-1)^j$. This compensates for reversal of the real orientation of the complex normal line in the residue, whose source and target differ by one twist. These rational maps identify the two residue sequences, including the Lefschetz quotient. Their complex-linear extensions take the conjugate variety's filtration to the coefficientwise conjugate filtration on the original Betti space. This follows by pulling back holomorphic forms to antiholomorphic forms, or by conjugating the logarithmic de Rham comparison. Transport the rational section by this identification and write $u'_i$ in the original coordinates.

Suppress the subscript $i$ and put $A=\Hom(V,P)$. The \emph{same} vector $s_\Q+\Xi$ is a lift of the identity in the two filtered Hom spaces. It satisfies both filtered conditions because it is real, and is the unique complex solution since
\[
 A_\C=F^0 A_\C\oplus\overline{F^0 A_\C}.
\]
In particular the two equations are linear constraints on one unknown matrix. The comparison on $\Hom(V,E)$ sends a map $s$ to $c_E s c_V^{-1}$. Differentiating its membership in the fixed de Rham filtration, using \eqref{eq:Dc} and $\Res s=\id_V$, gives
\begin{equation}\label{eq:both}
 D\Xi_i+u_i\in F^0 A_{s_i,\C},\qquad
 D\Xi_i+u'_i\in\overline{F^0 A_{s_i,\C}} .
\end{equation}
Here we use strictness on the kernel of $\Hom(V,E)\to\End(V)$. The second computation differentiates the comparison matrix of a separate summand. It uses the equality of the two real solutions at the point, without any differentiation rule for a conjugated number.

\proofstep{Dimension of the image.}
The equations in \eqref{eq:both} define a linear map from the full space of pairs $(u_i,u'_i)_i$ to $\bigoplus_i A_{s_i,\C}$. It is onto, since the choice $u_i=u'_i=-v_i$ gives output $v_i$. On the subspace in \eqref{eq:Dc} its image has codimension at most $c_0$. For a finite tuple $z$ of complex numbers the space $\{Dz:D\in\Der_K(\C,\C)\}$ has dimension $\trdeg_K K(z)$, by extending a maximal algebraically independent subtuple to a transcendence basis and using separability. We obtain
\begin{equation}\label{eq:loss}
 \trdeg_K K(\Xi_{s_1},\ldots,\Xi_{s_r})\ \ge\ rh-c_0.
\end{equation}

\proofstep{Removing the loss.}
For fixed $r$ call a paired tuple bad if all its surfaces belong to the indicated Noether--Lefschetz loci and its $rh$ entries are dependent over $F$. If the bad tuples were dense in the Zariski topology, their $N$-fold product would be dense in $T_{Nr}$ after reordering. Choose $N>c_0$ and a point of this product outside $Z_{T_{Nr}}$. The upper bound from the $N$ dependencies, one per block, is $N(rh-1)$ over $K$. The lower bound \eqref{eq:loss} is $Nrh-c_0$, a contradiction. Take the closure of the bad set together with $Z_{T_r}$. This gives the claimed proper subset in the paired product.
\end{proof}

\begin{corollary}\label{cor:primitive}
For every $F$ as above and every $r$ there are $r$ integrally null-homologous pushforwards of divisors on members of $B$ with all $rb_0$ primitive real coordinates jointly algebraically independent over $F$. For data over $k$ the divisors can be taken over $k$.
\end{corollary}
\begin{proof}
Choose a tuple given by \cref{thm:matrices}. For any nonzero rational vanishing Hodge vectors $\lambda_i$, the blockwise evaluation $\Xi_{s_i}\mapsto\Xi_{s_i}(\lambda_i)$ has full row rank over $\Q$. Such a map preserves algebraic independence of the output, since it has a rational right inverse. Apply \cref{lem:cycle,lem:descent}. Passing from a rational extension to the chosen integral cycle multiplies its representative by a nonzero integer and possibly adds a rational vector in the chosen basis. These operations preserve the assertion.
\end{proof}

The exceptional set in \cref{thm:matrices} lives on the product with the conjugate space. The argument gives no control over the size of its projection to $B^r$. The exceptional set of \cref{thm:uniform} lies on $B^r$ itself.

%% file: sections/06-cycles.tex
\section{The full Jacobian and fields of definition}\label{sec:cycles}

It remains to recover the $2q$ real coordinates along $H_L$. Projection to $P$ discards precisely the directions supplied by intersecting topologically trivial divisors with the moving surface. Over $\C$ we may specify these directions freely. To obtain cycles over $k$, we first prove a statement about algebraic points on an abelian variety.

\subsection{Real coordinates of algebraic points}

\begin{lemma}\label{lem:abelian}
Let $A/k$ be a positive-dimensional abelian variety and $F_0\subset\C$ a field of finite transcendence degree over $\Q$. Some $a\in A(k)$ has all its $2\dim A$ real coordinates in $H_1(A,\R)/H_1(A,\Z)$ algebraically independent over $F_0$.
\end{lemma}
\begin{proof}
We construct, for every $t\ge1$, a tuple of $t$ points with coordinates jointly independent over $k$.

\proofstep{A point generating a Zariski-dense subgroup.}
Set $k^+=k\cap\R$, $R=\Res_{k/k^+} A^t$, and $g=\dim R=2t\dim A$. Over $k$ the variety $R$ becomes $A^t\times\overline A^{\,t}$. Its $k^+$-points are conjugate pairs. Up to isogeny over $k^+$ decompose $R$ into $\prod_j B_j^{n_j}$ with simple, pairwise nonisogenous factors. Such a decomposition follows by taking successive complements using a polarization over $k^+$. The real closed field $k^+$ is large and has characteristic zero, so $B_j(k^+)\otimes\Q$ has infinite dimension by Fehm and Petersen \cite[Theorem~1.1]{FP}. It has infinite dimension also over $\End_{k^+}(B_j)\otimes\Q$, a finite-dimensional division algebra over $\Q$. Choose $n_j$ points independent over this algebra modulo torsion and map the combined tuple to $b\in R(k^+)$ by an isogeny.

The subgroup generated by $b$ is geometrically Zariski dense. Otherwise the identity component of its closure is a proper abelian subvariety defined over $k^+$, since the subgroup consists of rational points. The quotient is nonzero and $b$ maps to torsion there. Projecting up to isogeny to a simple factor yields a nonzero rational homomorphism to some $B_j$ taking the chosen tuple to zero modulo torsion. This contradicts the independence within that factor.

\proofstep{Translations of paths.}
On $R_\C$ consider the extension
\begin{equation}\label{eq:path}
 0\to V=H_1(R_\C)\to E_b=H_1(R_\C,\{0,b\})\to\Q(0)\to0
\end{equation}
using $[b]-[0]$ on the right. Its class in $J_\Q(V)$ is $b$ up to sign and torsion. Indeed, integration of invariant holomorphic one-forms on a path from $0$ to $b$ gives its logarithm modulo the lattice. These forms span $F^1$ of relative first cohomology, since they lift the absolute forms and the extra cohomology is of type $(0,0)$. Subtracting a real absolute class with the same integrals gives the filtered lift. This is also the Hodge realization of the one-motive $[\Z\to R_\C]$ sending $1$ to $b$ \cite[(10.1.3)]{DeligneIII}.

The kernel on the gradeds of the point group of \eqref{eq:path} is a vector subgroup $U_b\subseteq V$. Conjugation on this kernel is the action on $V$, so it is a rational Hodge substructure. If it were proper, it would give an abelian subvariety $B'\subsetneq R_\C$ by the corresponding complex subtorus and projectivity. The extension pushed to $V/U_b$ would split over $\Q$, since the action would factor through the reductive Mumford--Tate group of the pure gradeds. Its path interpretation on $R_\C/B'$ would make the image of $b$ torsion, contrary to density. Hence $U_b=V$.

\proofstep{The real form.}
Let $\iota$ denote the rational topological conjugation involution on \eqref{eq:path} from the $k^+$-structure. Choose a path $e$ in $R(\R)=A(\C)^t$ from $0$ to $b$, possible by connectedness. Then $\iota e=e$. On $V_\C$ the complex-linear extension of $\iota$ exchanges $F^0$ and $\overline{F^0}$, and its fixed space $V_\C^+$ projects isomorphically to the first $t$ factors in the product description. Thus $\dim V_\C^+=g$ and $V_\C^+\to V_\C/F^0$ is an isomorphism, since its kernel lies in the intersection of the two flags. There is a unique $z\in V_\C^+$ with $e+z\in F^0 E_{b,\C}$. The latter vector also belongs to the conjugate filtration by $\iota$-invariance. Conjugating coefficients now gives another solution, so $z$ is real. Its first projection gives the desired lifts up to sign and lattice translations.

For the algebraic pair $(R_k,\{0,b\})$ use Goel's comparison theorem \cite[Theorem~5.2(4)]{KZ}. The $k$-Zariski closure of the full comparison point with a Tate line in the isomorphism space, after extension to $\C$, is its right Mumford--Tate coset. Passing to relative degree one and dualizing induces the corresponding action on $E_b$ with surjective group projection. Consequently for every $v\in V_\C$ there is a $k$-derivation with $D(c_b)=c_b u_v$, where $c_b$ is the comparison on $E_b$ and $u_v$ kills $V$ and sends $e$ to $v$. Indeed, lift the infinitesimal translation to the full group, take the associated tangent vector at the comparison point, and extend the resulting derivation of its field of entries to $\C$.

The de Rham filtration is over $k$ and $\iota$ is rational. Differentiation gives $Dz+v\in F^0 V_\C$ and $Dz\in V_\C^+$. Consequently $Dz$ ranges over $V_\C^+$, proving independence of the $g$ real coordinates over $k$. Over $kF_0$ the transcendence degree drops by at most $\trdeg_\Q F_0$. Choosing $t$ larger than this number rules out one dependency per point, as required.
\end{proof}

\subsection{Completion of the construction}

\mainstatement*
\begin{proof}
Inductively enlarge the given field $F$ by the finitely many real coordinates already chosen. By \cref{cor:primitive} choose on a surface $j:S\hookrightarrow X$ in the fixed system an integral divisor $D'$ for which $j_*D'$ is integrally null-homologous and has all its primitive coordinates independent over the enlarged field. Use the rational splitting $H=H_L\oplus H_{\prim}$ with $H_{\prim}\simeq P$. The change from a lattice basis to an adapted rational basis and all rational changes of lift preserve algebraic independence. If $q=0$ this completes the induction step.

For $q>0$ let $M\in\Pic^0(X)$ and change the cycle to
\begin{equation}\label{eq:adjust}
 j_*(D'+j^*M),
\end{equation}
writing line bundles additively as divisor classes. This adds the intersection of $M$ with $c_1(\LL)$ and leaves integral homology unchanged. By functoriality of Abel--Jacobi for the graph of $j$ and its transpose, the added map on real tori is induced by
\[
 H_1(\Pic^0(X),\Q)=H^1(X)(1)
       \xrightarrow{\,L\,} H_L\subseteq H.
\]
It is an isomorphism onto $H_L$ over $\Q$, since $L^2:H^1(X)\to H^5(X)$ is an isomorphism with the corresponding twist.

Adjoin to the enlarged field all coordinates of the unadjusted point. Its transcendence degree remains finite. Over $\C$, choose $M$ with coordinates independent over this last field, possible since a field of finite transcendence degree over $\Q$ is countable. If $X$ is given over $k$, use \cref{lem:abelian} for $\Pic^0(X)$ and take $M$ over $k$. A $k$-point represents a line bundle over the algebraically closed field $k$. The new $H_L$ coordinates are an invertible rational linear transform of these independent numbers plus constants in the last field. Together with the unchanged primitive coordinates and all preceding blocks they are therefore algebraically independent over $F$. The construction is over $k$ whenever requested, by \cref{lem:descent} and the choice of $M$. Iteration proves the claim.
\end{proof}

\begin{proof}[Proof of \cref{cor:curves}]
For finitely many terms use their divisors $D'_i$ after the possible adjustment \eqref{eq:adjust} on surfaces $S_i$ in the same $|\OO_X(n)|$. For large $n$, restriction of degree-$n$ polynomials from projective space is surjective by Serre vanishing. Put $H_i=\OO_X(1)|_{S_i}$. A common large $a$ makes $aH_i$ and $D'_i+aH_i$ very ample for every $i$. Choose smooth irreducible members $C_i^-$ and $C_i^+$ respectively, meeting transversely in $S_i$, by Bertini. Their intersection number $a^2 H_i^2$ is positive. All choices can be made over $k$ for data over $k$. Their difference on $S_i$ is linearly equivalent to $D'_i$. Since $D'_i\cdot H_i=0$ by the projection formula, every curve has degree $an\deg X$.
\end{proof}

\subsection{Zero-cycles over a fixed function field}

Let $Y$ be a projective K3 surface and $E$ an elliptic curve over $K=k$ or $\C$. Their product has trivial canonical bundle. Here $H^3(Y\times E)=H^2(Y)\otimes H^1(E)$, so $b_3=44$, and the two missing real directions in the primitive projection are precisely the ones restored above.

\begin{corollary}\label{cor:function}
For every such $Y,E$ one has
\[
 \dim_\Q\left(\CH_0(Y_{K(E)})/\im\CH_0(Y)\right)_\Q\ge\aleph_0 .
\]
The same holds with $E$ replaced by any smooth connected projective curve admitting a nonconstant $K$-map to $E$. For $K=k$ equality holds.
\end{corollary}
\begin{proof}
Restrict cycles independent in $\Griff^2(Y\times E)_\Q$ by \cref{thm:rank} to the generic fiber over $E$. If a combination restricts to a constant class, the corresponding rational equivalence is defined over some nonempty open of $E$. Localization \cite[Tag~02RX]{Stacks} makes the combination rationally equivalent to
\[
 z\times E+\sum_j D_j\times p_j
\]
for a zero-cycle $z$ on $Y$, divisors $D_j$ on $Y$ and $p_j\in E(K)$, with rational coefficients. By K\"unneth, $\deg z=0$ and $\sum_jD_j$ is homologically trivial. The first term is algebraically trivial, and the other terms together are algebraically equivalent to $(\sum_jD_j)\times p_0$ for a fixed $p_0$. This too is algebraically trivial, contradicting independence for any nonzero combination. For a curve mapping to $E$, restriction followed by pushforward multiplies by the degree and sends constants to constants. Finally $k(E)$ and its finite extensions are countable.
\end{proof}
For comparison, Green, Griffiths and Paranjape \cite[Theorem~2]{GGP} prove nonvanishing in the second filtration step for surfaces of positive geometric genus over a number field after passage to an algebraic closure of a one-variable function field. Here the function field is specified and all constant cycles are factored out.

%% file: sections/07-joins.tex
\section{Invariant Griffiths groups of split Fano hypersurfaces}\label{sec:fano}

We apply \cref{thm:rank} to the coordinate actions suggested by Favero, Iliev and Katzarkov \cite[Examples~8.2--8.4, Conjecture~8.5]{FIK}. The conjecture lists two invariant groups for the sum over codimensions. We identify a codimension of infinite rank for each action and treat the single $\mu_3$ of Example~8.3 separately. There are two computations. The first uses joins on middle cohomology and detects independent reduced Abel--Jacobi classes. The second identifies the invariant rational Griffiths groups themselves by a quotient of a blowup.

\subsection{The actions and the result}

Let $f_i$ be ternary cubics defining smooth plane curves $E_i$, let $f$ define a smooth quartic surface $Y\subset\PP^3$, and let $h$ be a weighted quartic defining a smooth elliptic double cover $E\subset\PP(1,1,2)$. We assume the coefficient of $w^2$ in $h(y_0,y_1,w)$ is nonzero. After completing the square and rescaling, write $h=w^2+g(y_0,y_1)$ with $g$ square-free. In disjoint sets of variables put
\begin{align*}
 X_3&=\{f_1(x)+f_2(y)+f_3(z)=0\}\subset\PP^8,
 & G_3&=\mu_3^3/\mu_3^{\rm diag},\\
 X_4&=\{f(x)+g(y)+w^2=0\}\subset\PP(1^6,2),
 & G_4&=\mu_4 .
\end{align*}
The first action scales the three blocks separately. In the second $\zeta\in\mu_4$ acts by $x\mapsto\zeta x$ and fixes $y,w$. The hypersurfaces are smooth by the gradient criterion on the cones away from their vertices, and $X_4$ avoids the singular point of the weighted space.

\begin{theorem}\label{thm:fano}
For all such equations there are isomorphisms
\begin{align}
 \Griff^4(X_3)_\Q^{G_3}&\simeq\Griff^2(E_1\times E_2\times E_3)_\Q,
 \label{eq:cubic}\\
 \Griff^3(X_4)_\Q^{G_4}&\simeq\Griff^2(Y\times E)_\Q .
 \label{eq:quartic}
\end{align}
Both invariant spaces and their reduced Abel--Jacobi images have dimension $\aleph_0$. The same dimension statements hold for the order-two subgroup of $G_4$.
\end{theorem}

\paragraph{Comparison with the gradings in the question.}
For Example~8.2 the group of degrees is $\Z^3$ modulo $3(e_1-e_2),3(e_1-e_3)$. Write $\phi$ for summation. To evaluate a character $\chi$ of $\ker\phi$ one needs a kernel degree. With a section $s(1)=e_3$ the action on a homogeneous element of multidegree $m$ is multiplication by $\chi(m-s\phi(m))$. Thus the weights are $\chi(e_1-e_3),\chi(e_2-e_3),1$. A different section gives a common projective scalar. This specifies the projective action mentioned on p.~5 of \cite{FIK} and makes precise the character prescription on p.~50.

The printed relation in Example~8.4 is $(2,-4)$ in $\Z^2$, with block degrees $e_1$ and $e_2,2e_2$ \cite[pp.~51--52]{FIK}. It maps to $-2$ under summation, so summation does not descend. Also $4e_1-4e_2$ is nonzero in the printed quotient, so the two summands have different degrees. The stated kernel generator $(1,-2)$ itself has nonzero sum. The same issue occurs in the preprint \cite[Example~8.4]{FIKpre}. Using the difference $(4,-4)$ of the two quartic degrees gives the relative $\mu_4$ above. Using $(2,-2)$ gives its order-two subgroup, acting by $x\mapsto-x$, equivalently $y\mapsto-y$ with $w$ fixed. These are precise coordinate versions of the question. The deck transformation $w\mapsto-w$ has quotient $\PP^5$, so all its invariant rational Griffiths groups vanish by the transfer argument below. The distinction between these two involutions is essential.

\subsection{Joins and their transpose}

Let $Y_1\subset\PP^{a+1}$ and $Y_2\subset\PP^{b+1}$ be smooth hypersurfaces of degree $d\ge2$ and dimensions $a,b\ge1$, given by $f_1,f_2$. Put
\[
 Z=\{f_1(x)+f_2(y)=0\}\subset\PP^{a+b+3},\qquad
 J=\PP_{Y_1\times Y_2}\big(\OO(-1,0)\oplus\OO(0,-1)\big).
\]
We use lines for projectivization. Let $p:J\to Y_1\times Y_2$ be the projection and $j:J\to Z$ the map along the joining lines. Define
\[
                 \Phi=j_*p^*,\qquad \Psi=p_*j^* .
\]
Their codimension shifts are $+1,-1$. The relative block scalar $\mu_d$ acts along the fibers of $p$, hence fixes $\Phi$ of any cycle class. The primitive injection goes back to Ran \cite[\S4, Theorem~4.8]{Ran}. We record the normalization because we use the transpose twice.

\newpage
\begin{lemma}\label{lem:join}
For $u\in H^a(Y_1)_\prim\otimes H^b(Y_2)_\prim$ one has
\[
 \Psi\Phi(u)=-d\,u,\qquad \Phi(u)\in H^{a+b+2}(Z)_\prim .
\]
\end{lemma}
\begin{proof}
Blow up the disjoint centers $Y_1,Y_2$ in $Z$, embedded by setting the other block to zero. Denote the blowup by $\pi:\widetilde Z\to Z$ with exceptional divisors $E_1',E_2'$. The strict transform of the join is $J$, embedded by $\iota$. Indeed, near $Y_1$ set $y=tv$ in a blowup chart. The equation is $f_1(x)+t^d f_2(v)=0$ and the strict transform of the join has equation $f_2(v)=0$. It meets $t=0$ transversely. The same holds near $Y_2$. The divisor $f_1=0$ on $Z$ has multiplicity $d$ at both centers, so with $H_Z$ the hyperplane class
\[
             [J]=d\pi^*H_Z-dE_1'-dE_2' .
\]
On a fiber of $p$ the three classes on the right before coefficients each have degree one. Thus the normal bundle has fiber degree $-d$.

Let $v=\iota_*p^*u$. On $E_1'=Y_1\times\PP^{b+1}$ its restriction is the Gysin pushforward along $Y_2\hookrightarrow\PP^{b+1}$ on the second factor, by transversality. This vanishes by primitivity. Likewise $v|_{E_2'}=0$. By the blowup and projective bundle formulas \cite[Appendix~A, (9) and Theorem~A.2]{Li}, $v=\pi^*\pi_*v$. Indeed, the exceptional summands restrict to minus the positive powers of the tautological hyperplane class up to the fiber dimension, whereas a pullback restricts to the zeroth power. Independence of these powers kills every exceptional coefficient. Self-intersection now gives
\[
 \Psi\Phi(u)=p_*\iota^*\iota_*p^*u
            =p_*\big(c_1(N_{J/\widetilde Z})p^*u\big)=-d\,u .
\]
For odd middle degree primitivity follows from weak Lefschetz. In even degree pair with the middle hyperplane power. Pulling back to $J$ and integrating over $p$ gives a polynomial in the two hyperplane classes, which pairs to zero with $u$.
\end{proof}

\subsection{Detection on the two Fano varieties}\label{subsec:detect}

A split Hodge injection of weight $-1$ structures remains split after division by the level-one parts, since both the map and a left inverse preserve these parts. The same holds on applying $J_\Q$. We use this fact on total tensor products after the necessary Tate twists.

\paragraph{The cubic sevenfold.}
Put $Z_{12}=\{f_1(x)+f_2(y)=0\}\subset\PP^5$. Compose the two joins
\[
 \CH^2(E_1\times E_2\times E_3)_\Q
 \xrightarrow{\Phi_{12}\times\id}
 \CH^3(Z_{12}\times E_3)_\Q
 \xrightarrow{\Phi_{(12)3}}
 \CH^4(X_3)_\Q .
\]
On $H^1(E_1)\otimes H^1(E_2)\otimes H^1(E_3)$ the reverse composite gives $9$ times the identity after the forward maps, by \cref{lem:join}. The first image is primitive in the $Z_{12}$ factor, as needed for the second application. The other K\"unneth summands of $H^3(2)$ on the source are level one. Thus the map from the reduced source through $H^5(Z_{12}\times E_3)(3)$ to the reduced target for $H^7(X_3)(4)$ is split injective. The first join gives invariance under scaling the first block relative to the second. This action lifts through the second join by functoriality. Scaling the combined first two blocks relative to the third gives the other generator. The source has infinite reduced image by \cref{thm:rank}, so the invariant reduced image does too.

\paragraph{The quartic double fivefold.}
Introduce ordinary projective hypersurfaces
\[
 C=\{v^4+g(y)=0\}\subset\PP^2,\qquad
 Z'=\{f(x)+v^4+g(y)=0\}\subset\PP^6 .
\]
Both are smooth. The maps $u:C\to E$ and $\rho:Z'\to X_4$ given by $w=v^2$ are degree-two quotients by $\tau:v\mapsto-v$. Use the composite
\[
 \CH^2(Y\times E)_\Q\xrightarrow{(1\times u)^*}
 \CH^2(Y\times C)_\Q\xrightarrow{\Phi}
 \CH^3(Z')_\Q\xrightarrow{\rho_*}\CH^3(X_4)_\Q .
\]
The pullback lands in the $\tau$-invariants. Equivariance of the join preserves this property. Thus $\rho^*\rho_*=1+\tau_*$ acts on it by two. On $H^2(Y)_\prim\otimes H^1(E)$ the reverse map $(1\times u)_*\Psi\rho^*$ composed with the displayed map gives $2(-4)2=-16$ times the identity, by \cref{lem:join} and $u_*u^*=2$. All remaining source summands are level one after twisting by two. The relative $\mu_4$ on the $x$ block fixes the join image and commutes with $\tau$. This proves the reduced-image lower bound for $G_4$ and its subgroup by \cref{thm:rank}. Countability follows as in the proof of that theorem. If the defining equations are over $k$, the construction in each family uses cycles and correspondences over $k$.

\subsection{A quotient of the blowup}\label{subsec:quotient}

We now prove the isomorphisms in \cref{thm:fano}. In the notation of \cref{lem:join}, set $R=\PP^{a+1}\times\PP^{b+1}$. Resolving the two block projections gives the diagram
\begin{equation}\label{eq:diagram}
\begin{tikzcd}[column sep=large,row sep=large]
 J\arrow[r,hook,"\iota"]\arrow[d,"{[s:t]\mapsto[s^d:t^d]}"']&
 \widetilde Z\arrow[r,"\pi"]\arrow[d,"\nu"]& Z\\
 E_{\rm exc}\arrow[r,hook]&
 \Bl_{Y_1\times Y_2}R\arrow[r]& R .
\end{tikzcd}
\end{equation}
Here the left square is Cartesian and $\nu$ is the finite flat quotient by the relative $\mu_d$. To see this, the blowup is given over $R$ in the bundle of block lines by
\[
                   s^d f_1(x)+t^d f_2(y)=0 .
\]
Away from the centers this records the two block directions. At each end it is the blowup chart used above. Taking $[S:T]=[s^d:t^d]$ gives $Sf_1+Tf_2=0$ in the bundle with both line summands raised to the $d$th power. This is the closure of the graph of $[-f_2:f_1]$ in local frames, hence the blowup of the regular sequence $(f_1,f_2)$. On either affine bundle chart the map is base change of adjoining a $d$th root of a coordinate and is finite free of rank $d$. The exceptional divisor $E_{\rm exc}$ pulls back to $J$ with multiplicity one, since its ideal pulls back to the ideal of the two base equations.

For such a finite flat quotient $q_0:U_0\to U_1$ of smooth projective varieties by a group $G$ acting freely on a dense open, one has
\[
 q_{0*}q_0^*=|G|,\qquad q_0^*q_{0*}=\sum_{\gamma\in G}\gamma_*.
\]
Indeed the fiber product has as top-dimensional cycle the sum of the graphs, with multiplicity one on the free locus. Finiteness excludes additional components of that dimension over the branch locus. These identities apply to Chow groups and descend to Griffiths groups since the operations preserve algebraic equivalence and commute with cycle classes. All degree-two quotients in \cref{subsec:detect} and the deck quotient $X_4\to\PP^5$ are finite flat, locally defined by a monic quadratic. This proves in particular the vanishing assertion for the deck action.

For a smooth projective auxiliary factor $A$ multiply \eqref{eq:diagram} by $A$. The blowup formula \cite[Theorem~A.2]{Li} and projective bundle formula \cite[Tag~02TX]{Stacks} give decompositions on rational Griffiths groups. Indeed the summand maps and their inverses are algebraic correspondences, so they split both the homological kernels and the subgroups algebraically equivalent to zero. If
\[
 \Griff^*(A)_\Q=\Griff^*(Y_1\times A)_\Q
              =\Griff^*(Y_2\times A)_\Q=0 ,
\]
the two centers upstairs give no extra summands and $R\times A$ contributes none downstairs. Only the exceptional summand of the codimension-two center downstairs remains. Pulling it back by $\nu$ and pushing it down by $\pi$ yields
\begin{equation}\label{eq:griffjoin}
 \Phi\times\id_A:\Griff^{p-1}(Y_1\times Y_2\times A)_\Q
        \xrightarrow{\ \sim\ }\Griff^p(Z\times A)_\Q^{\mu_d}.
\end{equation}
The identification of the arrow follows by flat base change in the left square. For a further commuting finite group preserving each block and center and acting on $A$ so that the diagram is equivariant, it suffices that the three vanishing statements hold on its invariants. All the summand maps are equivariant and rational averaging is exact.

\begin{proof}[Completion of the proof of \cref{thm:fano}]
In dimensions at most two all rational Griffiths groups vanish. For divisors this follows from the Picard group, and for zero-cycles algebraic equivalence is determined by degree on a connected variety. Apply \eqref{eq:griffjoin} first to $E_1,E_2$ with $A$ a point, obtaining $\Griff^*(Z_{12})_\Q^{\mu_3}=0$, then with $A=E_3$. Apply it once more to $Z_{12},E_3$ with $A$ a point, retaining invariants of the first $\mu_3$. This gives \eqref{eq:cubic}. For \eqref{eq:quartic} use $Y,C$ and a point, then take $\tau$-invariants on both sides. The two degree-two transfers identify these with the groups for $Y\times E$ and $X_4$. The invariant space for the order-two subgroup of $G_4$ contains the full group's invariant space, which suffices for the dimension claim.
\end{proof}

\paragraph{The two-block cubic in Example~8.3.}
Let $Z_0=\{f_0=0\}\subset\PP^5$ be a smooth cubic fourfold whose Kuznetsov component is Fourier--Mukai equivalent to the derived category of a possibly twisted projective K3 surface $Y$. For a smooth plane cubic $E=\{h_3=0\}$, the sevenfold $\{f_0+h_3=0\}$ has an infinite-dimensional invariant reduced image in codimension four for the relative $\mu_3$. Write $\mathcal E$ for the Fourier--Mukai kernel in the direction from $Z_0$ to $Y$ and $\mathcal E^R$ for its right adjoint kernel. We use the two inverse correspondences in Fu and Vial \cite[p.~852, (30)--(32)]{FV}, also \cite[pp.~19--20, (33)--(35)]{FVpre}. With their transcendental projectors and Mukai components put
\[
 \Delta=\pi^4_{{\rm tr},Z_0}\circ v_3(\mathcal E^R)\circ\pi^2_{{\rm tr},Y},
 \qquad
 \Gamma=\pi^2_{{\rm tr},Y}\circ v_3(\mathcal E)\circ\pi^4_{{\rm tr},Z_0}.
\]
Here $\Delta\in\CH^3(Y\times Z_0)_\Q$, and the inverse identities are
\[
           \Delta\Gamma=\pi^4_{{\rm tr},Z_0},\qquad \Gamma\Delta=\pi^2_{{\rm tr},Y}.
\]
 The image of $H^2_{\rm tr}(Y)(1)$ lies in $H^4_{\rm tr}(Z_0)(2)$, hence is primitive.\footnote{We only need the displayed inverse identities. With ordinary cycle transposition the further identification of the inverse with the transpose in \cite[Theorem~7.2]{FV} has a sign issue. For $0\ne\eta\in H^{3,1}(Z_0)$ the first identity implies $\Gamma\eta\ne0$. On untwisted Betti cohomology the Hodge--Riemann relations give $\int_{Z_0}\eta\bar\eta<0$ and $\int_Y(\Gamma\eta)\overline{\Gamma\eta}>0$. If $\Gamma^t\Gamma$ were the identity on this summand, the projection formula for the underlying cycles would equate these integrals.}
Tensor with the identity on $H^1(E)$ and apply one join. The reverse map using $\Psi$ and $\Gamma$ gives $-3$ times the identity on the indicated tensor product. The discarded divisor part tensored with $H^1(E)$ is level one after twisting. The assertion follows from \cref{lem:join,thm:rank}. For an untwisted K3 surface the Fourier--Mukai property is automatic as noted after \cite[Theorem~3]{FV}. No association to a K3 surface is assumed for an arbitrary cubic fourfold.

%% file: sections/08-questions.tex
\section{Further questions}\label{sec:end}

\paragraph{The degree of a first pair.}
The argument gives a common section degree and a common curve degree for any prescribed finite number of pairs, with no numerical estimate. Even on the Fermat quintic it would be useful to give a concrete pair of low degree with dense orbit, or to bound the least degree needed for the stronger independence conclusion. The exact search below has no useful running-time estimate. We have not run the test on a particular pair of curves.

\paragraph{Fields of definition.}
Over the algebraic numbers, can one control the growth of the fields needed for successive independent classes? The Hilbert scheme argument proves descent to an algebraic closure, and the abelian part uses points chosen over a real closed field. Neither step gives a uniform degree bound. The argument with derivations also uses the finite transcendence degree of the field over which independence is required.

\paragraph{Beyond trivial canonical bundle.}
The equality $\dim B=h^{2,0}(S)_{\van}$ makes the entire allowed drop in flag dimension visible in the pure variation. When the left side is larger, optimality leaves room for a smaller translation group. It would be useful to identify geometric conditions under which additional Hodge constraints account for this difference, while still occurring densely.

\section*{AI assistance and verification}
OpenAI's Codex was used extensively in the mathematical research, including the development and checking of arguments, examination of source texts, preparation of the English manuscript, and separate AI reviews of sections and of the assembled paper. The recent comparison and computability theorems cited here are used as literature results. Their proofs have not been independently reconstructed in full. This manuscript has not undergone external peer review or formal proof verification. No numerical search for a curve pair is reported.

%% file: sections/09-search.tex
\section{Exact search over the algebraic numbers}\label[appendix]{app:search}

We give a Turing algorithm for the finite output of \cref{cor:curves}. Its inputs are algebraic equations with specified complex embeddings, encoded using minimal polynomials and isolating data. Its termination uses a theorem on polynomial relations between periods. Numerical tests for nonzero determinants alone would not certify algebraic independence.

\begin{theorem}\label{thm:algorithm}
Given equations over $k=\kk$ for a smooth connected projective threefold $X\subseteq\PP^N$ with $K_X\simeq\OO_X$ and an integer $r\ge1$, there is a terminating algorithm producing hypersurface sections $S_i$ and pairs $C_i^+,C_i^-$ as in \cref{cor:curves} with $rb_3(X)$ real Abel--Jacobi coordinates jointly algebraically independent over $k$. No irregularity restriction is required.
\end{theorem}

The following choice of open variety matters for this assertion. The sequence for $X\setminus S$ would compute only the primitive quotient if $q>0$. Instead take the complement of the two curves themselves. This keeps the full $H^3(X)$, at the cost of a two-term calculation with logarithmic forms.

\subsection{Candidates and integral topology}

Enumerate finite tuples of equations over $k$ by total encoding length, including a common positive degree $n$ and degree-$n$ equations for the sections. Use projective ideal operations, dimensions and the Jacobian criterion to require smooth surfaces and smooth connected curves on them. Require the two curves in a pair to be distinct and to meet transversely on the surface, with nonempty intersection. These checks can be performed by saturation and elimination, with connectedness also testable by triangulation. Use Hilbert polynomials to check equality of degrees across all $2r$ curves. Test that every difference is zero in $H_2(X,\Z)$ by Smith normal form on a compatible triangulation of the complex points, retaining an integral bounding three-chain $\Gamma$ for each pair.

For precision about effectivity, embed projective space as the rank-one Hermitian projectors of trace one. The real sets and the inclusions are semialgebraic over $k^+=k\cap\R$. Compatible triangulation and real quantifier elimination are available by \cite[Theorem~1.9, \S2.3.3, Theorem~3.12]{Coste}. One can even enumerate finite abstract complexes with semialgebraic graphs of homeomorphisms and test continuity, bijectivity and compatibility by quantifier elimination. For each fixed format, existence of graph parameters over $\R$ implies existence over $k^+$ by real closed field transfer. Fundamental classes of the curves use their complex orientations. To fix a sign on each connected smooth component, find an interior point of a top simplex where the semialgebraic parametrization is differentiable with full rank, and compare with a complex chart. Such points exist by smooth semialgebraic stratification and dimension, and differentiability and the determinant sign are first-order tests. Orient the remaining simplices by incidence.

Fix a pair and write $D=C^+\cup C^-$, $U=X\setminus D$. The components meet at finitely many points, so $H_3(D,\Z)=0$ and $H_2(D,\Z)$ is freely generated by their fundamental classes. Their common image has nonzero degree. The exact sequence of the pair and Poincar\'e duality give
\begin{equation}\label{eq:effectiveE}
 0\to H\longrightarrow H^3(U)(2)\longrightarrow\Q(0)\to0,
 \qquad H^3(U)(2)\simeq H_3(X,D)(-1),
\end{equation}
with right generator $[C^+]-[C^-]$. In fact the integral homology sequence is
\[
 0\to H_3(X,\Z)\to H_3(X,D;\Z)
    \to\Z\big([C^+]-[C^-]\big)\to0 .
\]
The quotient is free, so the two groups on the left have the same torsion and the sequence stays exact on removing it. By integral duality and \cite[Proposition~1.2]{Zhang} the integral chain $\Gamma$ represents a Betti lift $e$, and $H_3(X,\Z)$ modulo torsion gives a full lattice basis in the kernel, with the common twist understood. This is \eqref{eq:support} for the two curves. In particular strictness gives
\begin{equation}\label{eq:fdim}
 \dim_\C F^2 H^3(U,\C)= b_3(X)/2+1 .
\end{equation}

Here is an explicit way to compute the duality map used to compare integrals with these chains. After barycentric subdivision make $D$ a full subcomplex. Let $\rho$ be the sum of barycentric coordinates at vertices outside $D$. The set $N=\{\rho\le1/2\}$ retracts onto $D$, and $U$ retracts onto $M=\{\rho\ge1/2\}$ by rescaling the two groups of coordinates. Subdivide along the level to make both subcomplexes. For $a\in H^3(M)$ and $b\in H^3(X,N)$ compute
\[
 \big\langle a\smile b|_{(M,M\cap N)},[X]_{(M,M\cap N)}\big\rangle ,
\]
where the last class is the image of $[X]$ in $H_6(X,N)$ transported by simplicial excision. This realizes the perfect pairing of $H^3(U)$ with $H_c^3(U)=H^3(X,D)$. Evaluation on relative homology therefore converts it to the desired rational matrix, with order of cup factors fixing the sign. All operations are finite simplicial linear algebra. We can now express the injection of the kernel and the lift $e$ in coordinates dual to a homology basis of $U$.

\subsection{Computing the filtration by integrals}

Blow up $X$ along $C^+$ and then along the strict transform of $C^-$. The resulting smooth projective $\widetilde X$ compactifies $U$ with simple normal crossings boundary $D'$. Indeed near an intersection point take coordinates $x,y,z$ with $S=\{z=0\}$, $C^+=\{x=z=0\}$ and $C^-=\{y=z=0\}$. In the chart $z=xu$ the transformed second curve is $y=u=0$, transverse to the first exceptional divisor $x=0$. The other chart contains no further points of that strict transform over the intersection. This proves the assertion also when the two curves are disjoint. The blowups, transforms and affine charts are computable over $k$ by Rees algebras and elimination.

By Deligne's logarithmic comparison \cite[(3.2.2), Theorem~(3.2.5)]{DeligneII}, the required $F^2$ is the image in cohomology of the complex
\[
 \Omega^2_{\widetilde X}(\log D')\xrightarrow{d}
 \Omega^3_{\widetilde X}(\log D')
\]
in degrees two and three. For algebraic calculation of the filtered comparison see also \cite[Proposition~10.1 and \S10.1]{EZ}. Take a finite affine open cover with affine intersections trivializing the local equations of the boundary components. It may be refined by principal opens on which the component differentials extend to a cotangent frame, using nonzero minors. Forms on these opens are represented by regular coefficients and exterior products of ordinary and logarithmic differentials. Enumerate total degree-three \v Cech cocycles over $k$. They consist of three-forms $\omega_i$ on the opens and alternating two-forms $\eta_{ij}$ on overlaps satisfying
\begin{equation}\label{eq:cech}
 d\omega_i=0,\qquad \omega_j-\omega_i=d\eta_{ij},\qquad
 \eta_{ij}+\eta_{j\ell}=\eta_{i\ell}.
\end{equation}
All conditions reduce to algebraic identities in localizations. Affine acyclicity of the terms and flat extension of scalars show that the enumerated classes span the required filtration over $\C$. Indeed, GAGA on the projective compactification compares cohomology of each coherent term with its analytic counterpart. Comparison of the hypercohomology spectral sequences then gives the same filtered image.

To compute their periods, we explain why only absolutely convergent integrals of semialgebraic functions are needed. Represent a homology basis of $U$ by compact cycles in $M$. In the Hermitian projector embedding replace the inclusion of their finite supporting complex into $X$ by a fine piecewise linear approximation followed by the local nearest-point projection to $X$, as in \cite[\S10]{EZ}. The latter projection is Nash in a tube about the compact smooth manifold $X$. Use one subdivision and common vertex values on adjacent simplices. The straight-line homotopy followed by projection stays in $U$ on a sufficiently fine subdivision, by compactness and positive distance from $D$. All data can be taken over $k^+$. For instance one can enumerate subdivision depths and check existence and uniqueness of the minimizing point and nonsingularity of the normal projection in a neighborhood of the homotopy by real quantifier elimination. In the same test require that the projected point avoid $D$ for every point of the homotopy and every time in $[0,1]$. The normal bundle description near the zero section guarantees eventual success. The resulting maps are Nash on neighborhoods of the closed simplices. Identify them with maps into $\widetilde X\setminus D'$ by the inverse blowup isomorphism.

On a neighborhood of their compact union choose a $C^2$ semialgebraic partition of unity $\chi_\ell$ subordinate to the cover restricted to $U$. Explicitly, cover the union by finitely many ambient balls over $k^+$ whose closures on $X$ lie in the corresponding opens of $U$. Normalize the sum of functions $(\max(0,r^2-\|x-x_0\|^2))^3$ by dividing each by the sum, and group by open. Such balls can be found by enumeration and real quantifier elimination. On each open put $\beta_i=\sum_\ell\chi_\ell\eta_{\ell i}$, extending the supported terms by zero. Then $\beta_j-\beta_i=\eta_{ij}$, so the forms
\[
                       \omega_i-d\beta_i
\]
glue to a closed $C^1$ form. Subtracting the total coboundary of $(\beta_i)$ in \eqref{eq:cech} shows it represents the same class on this neighborhood. To verify the assertion for finite differentiability, first use a smooth partition on this cover. The resulting form and ours differ by a global exact form since their $\beta_j-\beta_i$ agree.

After subdivision each simplex lies in one open, and all integrands are bounded there. Their real and imaginary parts have semialgebraic graphs over $k^+$, including derivatives, by the first-order definition of differentiation. Integrals are therefore differences of volumes of semialgebraic strict hypographs of positive and negative parts. Goel \cite[Theorems~1.2, 7.3 and Proposition~8.1]{KZ} computes the full polynomial relation ideal over $k$ of any finite tuple of these periods. Taking the tuple of real and imaginary parts also supplies their conjugate complex periods, by linear substitution. The common Tate scalar has no effect on the subspace.

\clearpage
\subsection{Exact elimination and termination}

Using this relation algorithm, test column ranks of the enumerated period matrices until the rank in \eqref{eq:fdim} is reached. Denote the resulting basis matrix by $P_D$, and the injection in \eqref{eq:effectiveE} in the chosen lattice basis by $J_D$. In the field generated by the joint period entries and their conjugates solve
\begin{equation}\label{eq:solve}
 P_D a-J_D z=e,\qquad \overline{P_D}\,b-J_D z=e .
\end{equation}
The unique solution for $z$ is real by \eqref{eq:real} and the complementary filtrations in the kernel. It gives the Abel--Jacobi lift relative to the bounding chain, in the chosen sign convention. Different integral lifts differ by lattice vectors. The use of an integral bounding chain allows one to fix the lift even for computing its individual relations.

Finally compute the period relation ideal \emph{jointly for all pairs}. For each denominator $d$ occurring in the rational expressions from \eqref{eq:solve}, introduce its inverse by $du=1$. Add graph equations for the coordinates and eliminate everything except the $rb_3(X)$ real coordinates. The starting ideal is the kernel of evaluation in $\C$. Localizing at the nonzero denominators and adjoining the graph preserves this embedding, so contraction gives the exact relation ideal for the chosen lifts. Accept precisely when it is zero.

Each candidate that passes the geometric tests has a terminating verification by \eqref{eq:fdim} and the spanning argument. Existence in \cref{cor:curves} over $k$ proves termination of the outer search, without an input threshold for $n$. This proves \cref{thm:algorithm}.

\paragraph{Sequential search.} One can also produce an infinite sequence term by term by retaining previous pairs and testing each enlarged tuple, allowing degrees to vary between steps. At each step \cref{thm:main,cor:curves} apply over the field generated by all preceding coordinates, which has finite transcendence degree.

\paragraph{Testing density alone.} For a given admissible tuple over $k$, density itself can be decided from the ideal. Reduce $1$ and the coordinate variables to normal forms for a Gr\"obner basis. Write their finitely many algebraic coefficients in a rational basis of a common number field and test linear independence over $\Q$. This is precisely Kronecker's criterion. The algorithm gives no practical complexity bound and makes no decision about algebraic equivalence of arbitrary cycles.

%% file: main.bbl
\begin{thebibliography}{{Ope}26b}

\bibitem[BPS12]{BPS}
Patrick Brosnan, Greg Pearlstein, and Christian Schnell.
\newblock The locus of {Hodge} classes in an admissible variation of mixed
  {Hodge} structure, 2012.
\newblock \arx{1002.4422v3}.

\bibitem[CL13]{CL}
Xi~Chen and James~D. Lewis.
\newblock Dynamics of special points on intermediate {Jacobians}, 2013.
\newblock \arx{1304.0280v1}.

\bibitem[Cle83]{Clemens}
Herbert Clemens.
\newblock Homological equivalence, modulo algebraic equivalence, is not
  finitely generated.
\newblock {\em Publications Math\'ematiques de l'IH\'ES}, 58:19--38, 1983.
\newblock
  \href{https://www.numdam.org/article/PMIHES_1983__58__19_0.pdf}{Numdam}.

\bibitem[Cos02]{Coste}
Michel Coste.
\newblock An introduction to semialgebraic geometry, 2002.
\newblock Lecture notes, October 2002, posted in 2026 as \arx{2611.31550v1}.

\bibitem[CT98]{CT}
James~A. Carlson and Domingo Toledo.
\newblock Discriminant complements and kernels of monodromy representations,
  1998.
\newblock \arx{alg-geom/9708002v3}.

\bibitem[Del71]{DeligneII}
Pierre Deligne.
\newblock Th\'eorie de {Hodge}, {II}.
\newblock {\em Publications Math\'ematiques de l'IH\'ES}, 40:5--57, 1971.
\newblock \href{https://www.numdam.org/item/PMIHES_1971__40__5_0.pdf}{Numdam}.

\bibitem[Del74]{DeligneIII}
Pierre Deligne.
\newblock Th\'eorie de {Hodge}, {III}.
\newblock {\em Publications Math\'ematiques de l'IH\'ES}, 44:5--77, 1974.
\newblock \href{https://www.numdam.org/item/PMIHES_1974__44__5_0.pdf}{Numdam}.

\bibitem[FIK12]{FIKpre}
David Favero, Atanas Iliev, and Ludmil Katzarkov.
\newblock On the {Griffiths} groups of {Fano} manifolds of {Calabi--Yau Hodge}
  type, 2012.
\newblock \arx{1212.2608v1}.

\bibitem[FIK14]{FIK}
David Favero, Atanas Iliev, and Ludmil Katzarkov.
\newblock On the {Griffiths} groups of {Fano} manifolds of {Calabi--Yau Hodge}
  type.
\newblock {\em Pure and Applied Mathematics Quarterly}, 10(1):1--55, 2014.
\newblock
  \href{https://intlpress.com/site/pub/files/_fulltext/journals/pamq/2014/0010/0001/PAMQ-2014-0010-0001-a001.pdf}{Journal
  version}.

\bibitem[FP19]{FP}
Arno Fehm and Sebastian Petersen.
\newblock Ranks of abelian varieties and the full {Mordell--Lang} conjecture in
  dimension one, 2019.
\newblock \arx{1912.10710v1}.

\bibitem[FV23a]{FV}
Lie Fu and Charles Vial.
\newblock Cubic fourfolds, {Kuznetsov} components, and {Chow} motives.
\newblock {\em Documenta Mathematica}, 28:827--856, 2023.
\newblock \href{https://doi.org/10.4171/DM/925}{doi:10.4171/DM/925}.

\bibitem[FV23b]{FVpre}
Lie Fu and Charles Vial.
\newblock Cubic fourfolds, {Kuznetsov} components and {Chow} motives, 2023.
\newblock \arx{2009.13173v2}.

\bibitem[GGP04]{GGP}
Mark Green, Phillip Griffiths, and Kapil~H. Paranjape.
\newblock Cycles over fields of transcendence degree 1.
\newblock {\em Michigan Mathematical Journal}, 52:181--187, 2004.
\newblock
  \href{https://publications.ias.edu/sites/default/files/cyclesoverfields.pdf}{Author's
  copy}.

\bibitem[Goe26a]{KZ}
Dave Goel.
\newblock {Kontsevich} and {Zagier}'s (2001) {Problem 1} solved: all algebraic
  relations among periods are decidable, 2026.
\newblock Preprint, \hexp{2612.01785v1}.

\bibitem[Goe26b]{Goel}
Dave Goel.
\newblock The mixed {Hodge Zilber--Pink} conjecture proven, disproving a
  published density test, 2026.
\newblock Preprint,
  \href{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/blob/cc69c446f1bc112a987a154cf6053c1bb8fb1c65/paper/mixed_hodge_zilber_pink_conjecture_v2.tex}{v2,
  20 December},
  \href{https://doi.org/10.5281/zenodo.25450013}{doi:10.5281/zenodo.25450013}.

\bibitem[Gre85]{Green}
Mark~L. Green.
\newblock The period map for hypersurface sections of high degree of an
  arbitrary variety.
\newblock {\em Compositio Mathematica}, 55(2):135--156, 1985.
\newblock
  \href{https://www.numdam.org/article/CM_1985__55_2_135_0.pdf}{Numdam}.

\bibitem[KU24]{KU}
Nazim Khelifa and David Urbanik.
\newblock Existence and density of typical {Hodge} loci, 2024.
\newblock \arx{2303.16179v2}.

\bibitem[Li09]{Li}
Li~Li.
\newblock Chow motive of {Fulton--MacPherson} configuration spaces and
  wonderful compactifications, 2009.
\newblock \arx{math/0611459v2}.

\bibitem[LL26]{LL}
Christopher~D. Long and Antoine-Auguste {Le Blanc}.
\newblock A relative {Grothendieck--Andr\'e} period theorem for arbitrary mixed
  {Nori} motives, 2026.
\newblock Preprint, \hexp{2612.01663v1}.

\bibitem[Lon26]{Long}
Christopher~D. Long.
\newblock Independent {Ceresa} classes on a fixed elliptic cube, 2026.
\newblock Preprint, \hexp{2612.02699v1}.

\bibitem[Mas24]{Mason}
Edoardo Mason.
\newblock Density of {Noether--Lefschetz} loci for surfaces in {Fano} and
  {Calabi--Yau} threefolds, 2024.
\newblock \arx{2410.16974v2}.

\bibitem[NW07]{NW}
Andrew Neitzke and Johannes Walcher.
\newblock Background independence and the open topological string wavefunction,
  2007.
\newblock \arx{0709.2390v1}.

\bibitem[{Ope}26a]{Adelic}
{OpenAI}.
\newblock Adelic comparison for tensors and {Hodge} filtrations, 2026.
\newblock Preprint, 11 December.
  \oaisrc{Adelic-comparison-for-tensors-and-Hodge-filtrations}.

\bibitem[{Ope}26b]{EZ}
{OpenAI}.
\newblock Effective {Zilber--Pink} for mixed {Shimura} varieties, 2026.
\newblock Preprint, 11 December.
  \oaisrc{Effective-Zilber-Pink-for-mixed-Shimura-varieties}.

\bibitem[Ran80]{Ran}
Ziv Ran.
\newblock Cycles on {Fermat} hypersurfaces.
\newblock {\em Compositio Mathematica}, 42(1):121--142, 1980.
\newblock \href{https://www.numdam.org/item/CM_1980__42_1_121_0.pdf}{Numdam}.

\bibitem[Sch09]{Schnell}
Christian Schnell.
\newblock Primitive cohomology and the tube mapping, 2009.
\newblock \arx{0711.3927v2}.

\bibitem[SS26]{SS}
Ari Shnidman and Naomi Sweeting.
\newblock Nonvanishing of modified diagonal classes via semistable reduction,
  2026.
\newblock \arx{2612.00336v1}.

\bibitem[{The}26]{Stacks}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, {Chow} homology and {Chern} classes, 2026.
\newblock Tags \href{https://stacks.math.columbia.edu/tag/02RX}{02RX} and
  \href{https://stacks.math.columbia.edu/tag/02TX}{02TX}.

\bibitem[Voi94]{Voisin94}
Claire Voisin.
\newblock Sur l'application d'{Abel--Jacobi} des vari\'et\'es de {Calabi--Yau}
  de dimension trois.
\newblock {\em Annales Scientifiques de l'\'Ecole Normale Sup\'erieure, s\'erie
  4}, 27(2):209--226, 1994.
\newblock
  \href{https://www.numdam.org/item/ASENS_1994_4_27_2_209_0.pdf}{Numdam}.

\bibitem[Voi00]{Voisin}
Claire Voisin.
\newblock The {Griffiths} group of a general {Calabi--Yau} threefold is not
  finitely generated.
\newblock {\em Duke Mathematical Journal}, 102(1):151--186, 2000.
\newblock
  \href{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/griffithsgroup.pdf}{Author's
  copy}.

\bibitem[Voi04]{VoisinInt}
Claire Voisin.
\newblock On integral {Hodge} classes on uniruled or {Calabi--Yau} threefolds,
  2004.
\newblock \arx{math/0412279v1}.

\bibitem[Zha23]{Zhang}
Yilong Zhang.
\newblock Topological {Abel--Jacobi} map and mixed {Hodge} structures, 2023.
\newblock \arx{2109.05717v3}.

\bibitem[Zha24]{ZhangTube}
Yilong Zhang.
\newblock Monodromy of primitive vanishing cycles for hypersurfaces in
  {$\mathbb P^4$}, 2024.
\newblock \arx{2401.07202v1}.

\end{thebibliography}
